\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{microtype,booktabs,longtable,array,enumitem}
\usepackage{fancyvrb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A proof of the scheme-theoretic Humphreys conjectures},pdfauthor={Qiyue Tang},pdfsubject={Reduced support schemes of tilting modules}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\DeclareMathOperator{\wfd}{wfd}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Lie}{Lie}
\newcommand{\kk}{\Bbbk}
\newcommand{\Gm}{\mathbb G_{\mathrm m}}
\newcommand{\cN}{\mathcal N}
\newcommand{\cO}{\mathcal O}
\newcommand{\cD}{\mathcal D}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cW}{\mathcal W}
\newcommand{\bG}{\mathbf G}
\newcommand{\wt}[1]{\langle #1\rangle}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\red}{\mathrm{red}}
\newcommand{\der}{\mathrm{der}}
\title[The scheme-theoretic Humphreys conjectures]{A proof of the scheme-theoretic Humphreys conjectures}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 13, 2026}
\begin{document}
\begin{abstract}
We prove the relative and traditional scheme-theoretic Humphreys
conjectures for connected reductive groups over algebraically closed
fields of positive characteristic exceeding the Coxeter number of every
simple factor.  We also prove that the self-extension support scheme of
every finite-dimensional tilting module is reduced.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Let $\kk$ be an algebraically closed field of characteristic $p>0$, and
let $\bG$ be a connected reductive algebraic group.  Put $G=\bG^{(1)}$,
let $\bG_1$ be the kernel of the relative Frobenius morphism
$\bG\to G$, and let $\cN\subset\Lie(G)$ be the nilpotent cone.
Write $h$ for the largest Coxeter number of the simple factors, with
$h=1$ for a torus; a subscript specifies the group whose Coxeter
numbers are used.  Throughout the paper, $p>h$.

The cohomology calculation of Andersen--Jantzen and
Friedlander--Parshall identifies the graded algebra
\begin{equation}\label{eq:ring}
 R=H^\bullet(\bG_1,\kk)\cong\kk[\cN],
\end{equation}
where linear functions have cohomological degree two
\cite{AJ,FP}.  For any finite-dimensional $\bG$-modules $M,N$,
$\Ext^\bullet_{\bG_1}(M,N)$ is a finitely generated graded
$R$-module \cite{FS}.  Its support scheme is
$\Spec(R/\Ann_R\Ext^\bullet_{\bG_1}(M,N))$.
For a finitely generated $R$-module $E$, write $\supp_R E$ for its underlying closed support.
All support annihilators and orbit-closure ideals $I_Z$ are taken in
the ring \eqref{eq:ring} on
the Frobenius-twisted nilpotent cone.

\subsection{The statements}

Choose a maximal torus and a Borel subgroup of $\bG$.  Let
$\mathbf X$ be the character lattice, $\Phi$ the root system,
$\Phi^+$ the positive roots, $\mathbf X_+$ the dominant weights,
and $W$ the finite Weyl group, with longest element $w_0$.  Put
$\rho=\frac12\sum_{\alpha\in\Phi^+}\alpha$ and
\[
 W_{\mathrm{aff}}=\mathbb Z\Phi\rtimes W,
 \qquad W_{\mathrm{ext}}=\mathbf X\rtimes W.
\]
Here $t_\mu$ denotes translation by $\mu$.  Write $\ell$ for Coxeter
length on $W_{\mathrm{aff}}$, extended to $W_{\mathrm{ext}}$ by giving
the stabilizer of the fundamental alcove length zero.  The $p$-dilated
dot action is
$(t_\mu v)\bullet\nu=p\mu+v(\nu+\rho)-\rho$.
We use ordinary Kazhdan--Lusztig two-sided cells: two elements lie in
the same cell when their canonical-basis elements generate the same
based two-sided ideal of the affine Hecke algebra.  This relation is
extended to $W_{\mathrm{ext}}$ by the length-zero subgroup.
Lusztig's cell--orbit correspondence assigns to $w\in W_{\mathrm{ext}}$
a nilpotent $G$-orbit $C(w)$ \cite{LusztigCells,ARsurvey}.

A module is tilting if it has both a Weyl filtration and a dual Weyl
filtration.  Denote the indecomposable tilting module of highest weight
$\nu\in\mathbf X_+$ by $T(\nu)$.  For $\lambda\in\mathbf X_+$, let
$w_\lambda$ be the unique shortest element of $Wt_\lambda W$ and put
\[
 T_\lambda=T(w_\lambda\bullet0),\qquad
 Z_\lambda=\overline{C(w_\lambda)}_{\red}.
\]
The subscript $\red$ specifies the reduced induced scheme structure.
For a reduced closed subscheme $Z\subset\cN$, write
$I_Z\subset R$ for its defining ideal.

\begin{theorem}\label{thm:relative}
For every $\lambda\in\mathbf X_+$,
\begin{equation}\label{eq:relative-main}
 \Ann_R H^\bullet(\bG_1,T_\lambda)=I_{Z_\lambda}.
\end{equation}
In particular, $I_{Z_\lambda}H^\bullet(\bG_1,T_\lambda)=0$.
\end{theorem}

This is the scheme-theoretic relative Humphreys conjecture,
Conjecture~3.7 of \cite{ARsurvey}.  The equality is stronger than the
equality of the radicals of the two ideals: it excludes any nilpotent
thickening of the predicted orbit closure.

\begin{corollary}\label{cor:radical}
For every finite-dimensional tilting $\bG$-module $T$, the ideal
$\Ann_R\Ext^\bullet_{\bG_1}(T,T)$ is radical.
\end{corollary}

Let $W_{\mathrm{ext}}^{\varnothing}$ denote the elements of minimal
length in their cosets $Ww$.  The traditional scheme-theoretic
assertion is Conjecture~3.6 of \cite{ARsurvey}.

\begin{corollary}\label{cor:traditional}
Let $w\in W_{\mathrm{ext}}^{\varnothing}$ and $T=T(w\bullet0)$.
Then
\[
 \Ann_R\Ext^\bullet_{\bG_1}(T,T)
 = I_{\overline{C(w)}_{\red}}.
\]
\end{corollary}

Corollary~\ref{cor:traditional} combines the reducedness assertion
of Corollary~\ref{cor:radical} with the ordinary support formula
\begin{equation}\label{eq:ordinary-input}
 \supp_R\Ext^\bullet_{\bG_1}(T(w\bullet0),T(w\bullet0))
 =\overline{C(w)},
\end{equation}
of \cite[Theorem~1.1]{UserHumphreys}.

\subsection{Background and previous results}

Support varieties connect the cohomology of finite group schemes with
the geometry of nilpotent elements.  Friedlander--Parshall developed
the theory for restricted Lie algebras in 1986 \cite{FPSupport}.
Restriction of a rational $\bG$-module to $\bG_1$ brings it into this
setting.  The calculations of Andersen--Jantzen in 1984 and
Friedlander--Parshall in 1986 identify the cohomology ring with the
coordinate ring of the nilpotent cone when $p>h$ \cite{AJ,FP}.
The support of a rational module is invariant under the connected
group action.  Since the nilpotent cone has finitely many orbits,
each irreducible component of the support is an orbit closure.
The problem is to determine the orbits attached to a representation.

The combinatorial orbit labels come from Lusztig's theory of cells.
His 1989 paper \emph{Cells in affine Weyl groups. IV}
\cite{LusztigCells} relates affine two-sided cells to unipotent
classes, and hence to nilpotent orbits.  This connects the canonical
basis of an affine Hecke algebra with orbit geometry.  In 1997
Humphreys proposed, as Hypothesis~12 of \cite{Humphreys}, that this
correspondence describes the supports of indecomposable tilting modules
with regular highest weights.  The proposal arose from comparing
modular representations of semisimple groups with representations of
their Lie algebras.  Translation functors give the equivalent
formulation using lower closures of alcoves; see \cite[\S8.2]{AHR}
and \cite[Remark~3.4]{ARsurvey}.  Including the lower walls gives
each dominant weight a unique alcove label.

The quantum-group analogue was established first.  Ginzburg--Kumar
identified small-quantum-group cohomology with functions on a
nilpotent cone in 1993 \cite{GK}.  Ostrik computed the supports of
quantum tilting modules in type $A$ in 1998 \cite{Ostrik}.
In 2006 Bezrukavnikov identified the complexes computing quantum
tilting cohomology with simple perverse-coherent sheaves
\cite{Bezrukavnikov}.  These sheaves have the predicted reduced orbit
closure as their scheme-theoretic support.  This proves the relative
quantum statement in every type; the passage to the traditional quantum
statement is explained in \cite[\S8.4]{AHR}.

In positive characteristic, Cooper's 2010 work gives support formulas for
several infinite families of $\mathrm{GL}_n$ tilting modules, including
singular weights, characteristic two, and families associated with hook
partitions \cite{Cooper}.  Hardesty's 2018 paper proves the type-$A$ conjecture for
$p>h$ \cite[Theorem~1.4.1]{Hardesty}.  His argument uses the partition
description of affine cells for the upper support inclusion and
comparison with quantum tilting modules for the lower inclusion.
Achar--Hardesty--Riche's 2019 paper proves the predicted lower inclusion
in every type for $p>h$, and equality for $p$ larger than a bound depending
on the root system \cite[Theorems~1.1 and~9.3]{AHR}.  They introduced
integral exotic parity objects and compared their supports with those
of their characteristic-zero fibers.  Their large-characteristic
argument also yields the scheme-theoretic assertions, as explained in
\cite[\S3.5]{ARsurvey}.

The relative formulation concerns $H^\bullet(\bG_1,T)$, while the
traditional formulation concerns $\Ext^\bullet_{\bG_1}(T,T)$.
Achar--Hardesty formulated both scheme-theoretic versions in
\cite[Conjectures~7.1 and~7.2]{AHcot}, first posted in 2020 and
published in 2024.  Their Theorem~7.6 proves the
relative version for $\mathrm{GL}_N$ and $p>N$, and Corollary~7.7 gives
the traditional version.  The proof constructs co-$t$-structures on
the nilpotent cone and parabolic Springer resolutions.  In type $A$,
every nilpotent orbit is Richardson, so these resolutions cover every
orbit closure.

Their subsequent paper \cite{AHsilting}, first posted in 2021 and
published in 2024, constructs the same supportive coheart directly
from nilpotent orbits and tilting bundles on them.
The resulting silting objects compute the nonzero cohomology of
indecomposable tilting modules and prove the relative closed-support
formula for all $p>h$.  Their orbit construction gives the underlying
closed support.  The scheme-theoretic question asks in addition whether
the ideal of the reduced orbit closure annihilates every cohomology
sheaf.  The distinction appears in the 2026 account
\cite[Conjectures~3.6--3.7 and Remark~3.11]{ARsurvey}.
Theorem~\ref{thm:relative} establishes this annihilation for every type
throughout $p>h$.  Tensor--Hom adjunction then gives
Corollary~\ref{cor:radical}, and the ordinary support theorem
\cite{UserHumphreys} identifies the orbit in
Corollary~\ref{cor:traditional}.

\subsection{The proof}

The geometric assertion proved here is
\begin{equation}\label{eq:geometric-goal}
 I_{\overline C_{\red}}\,
 \mathcal H^q\bigl(\cS_{\cN}(C,\cT)\bigr)=0
 \qquad(q\in\mathbb Z),
\end{equation}
where $\cS_{\cN}(C,\cT)$ is the supportive silting complex associated
with a nilpotent orbit $C$ and a tilting orbit bundle $\cT$;
$\mathcal H^q$ denotes ordinary cohomology sheaves.
We construct a bounded coherent complex on the reduced closure
$\overline C_{\red}$ whose pushforward has
$\cS_{\cN}(C,\cT)$ as a direct summand.

The coefficient estimate needed for this construction is stable under
arbitrary quotients.  For the conormal bundle $\cW$ to a closed orbit in
a smooth Lie-algebra neighborhood, let
$A=\gr_{I_{C/Y}}\cO_Y$ be the normal-cone algebra of any intervening
closed subscheme $Y$.  Its ordinary degree $r$ and its Kazhdan weight
$c$ are distinct.  Here $\wfd$ is the least length of a resolution by Weyl-filtered
modules.  For simple $G$ outside type $A$, every nonzero weight
component $(A_r)_c$ satisfies
\[
 \wfd (A_r)_c\le c-1\qquad(r>0),
 \qquad c\ge2r.
\]
For classical groups this follows from an estimate in natural tensor
degree.  For exceptional groups, strong linkage reduces the estimate
to finite inequalities on affine faces, and a norm estimate treats
the remaining low degrees.  The comparison of centralizer weights uses
the embedded reductive models supplied by Cotner \cite{Cotner}.

An extended Rees construction converts these normal-cone estimates
into a finite filtration of an adjunction cocone on $Y$.
This yields the strict estimates required to correct a coherent
extension at each boundary orbit.  The corrections take place on the
reduced closure throughout.  The established classification of the
ambient supportive coheart then identifies the desired direct summand.
The finite root-system inequalities are verified with integer and
rational arithmetic; their complete verification procedure and exact
input data are specified in Appendix~\ref{app:verification}.

\section{Orbit categories and geometric inputs}\label{sec:geometry-inputs}

Put $\Gamma=G\times\Gm$, acting on $\Lie(G)$ by
$(g,z)x=z^{-2}\operatorname{Ad}(g)x$.
Write $\Coh^\Gamma(Y)$ for the category of $\Gamma$-equivariant
coherent sheaves on a $\Gamma$-scheme $Y$.
An internal shift $\wt k$ changes a torus weight by $-k$;
$[n]$ denotes cohomological shift.  Unless a different category is
specified, $\Hom_Y$ denotes Hom in $D^b\Coh^\Gamma(Y)$.  In particular, a module of
Kazhdan weight $c$ is written as a weight-zero module shifted by
$\wt{-c}$.

Let $C$ be a nilpotent orbit, choose $x\in C$, and choose a cocharacter
$\tau:\Gm\to G$ associated with $x$.  Thus
$\operatorname{Ad}(\tau(z))x=z^2x$, and $\tau$ takes values in the
derived group of a Levi subgroup in which $x$ is distinguished.
Here distinguished means that every torus in its centralizer lies in
the center of that Levi.  The homomorphism
$z\mapsto(\tau(z),z)$ lies in the $\Gamma$-stabilizer of $x$ and is
called the Kazhdan torus.
Write $U_x$ for the unipotent radical of $Z_G(x)$.  Then
\[
 Z_G(x)=L\ltimes U_x,\qquad
 L=Z_G(x)\cap Z_G(\tau),\qquad H=L^\circ.
\]
The stabilizer $\Gamma_x=\operatorname{Stab}_\Gamma(x)$ is
$(\Gm\times L)\ltimes U_x$, where the first factor is the Kazhdan
torus.  Its action on $U_x$ has strictly positive weights.  The finite group $L/H$ has order prime to $p$.
Equivariant coherent sheaves on the homogeneous orbit are equivalent
to finite-dimensional stabilizer representations; in particular they
are vector bundles.  We use this equivalence for orbit bundles and their
fibers throughout.  A bare Weyl or tilting orbit bundle will always
mean the inflation of such a module for $L$, with trivial unipotent
action and Kazhdan weight zero.  All other weights are written as
internal shifts.

\subsection{Filtration dimension and co-\texorpdfstring{$t$}{t}-structures}

For a connected reductive group $H$, write $\Delta_H(\nu)$ and
$\nabla_H(\nu)$ for its Weyl and dual Weyl modules, and
$L_H(\nu)$ for its simple module of highest weight $\nu$.  Subscripts
are omitted when the group is fixed.  A Weyl-filtered
module has a finite filtration with factors $\Delta_H(\nu)$.
The number $\wfd_H M$ is the least length of a resolution of $M$
by Weyl-filtered modules.  Ext groups for $H$ are computed in the
category of rational $H$-modules.  Equivalently, $\wfd_H M$ is the largest
possibly nonzero degree of $\Ext_H^i(M,\nabla_H(\nu))$ as $\nu$ varies.
The finite highest-weight subcategories give finite such resolutions for
every finite-dimensional module.  Tensor products of Weyl-filtered modules
are Weyl filtered; consequently
\begin{equation}\label{eq:tensor-wfd}
 \wfd(M\otimes N)\le\wfd M+\wfd N.
\end{equation}
Finite extensions preserve a common upper bound.
For a reductive group $L$ with identity component $H$ and
$p\nmid|L/H|$, Weyl and costandard modules are obtained from their
$H$-counterparts by finite induction and taking direct summands.
We use the same resolution and Ext definition of $\wfd_L$.
Restriction of these modules and exactness of component-group
invariants transfer the connected bounds to $L$.

We use co-$t$-structures with the convention
\[
 \cD_{\ge b}=\cD_{\ge0}[-b],\qquad
 \cD_{\le b}=\cD_{\le0}[-b].
\]
The halves are closed under direct summands and satisfy
$\cD_{\ge0}[-1]\subset\cD_{\ge0}$,
$\cD_{\le0}[1]\subset\cD_{\le0}$, and
$\Hom(\cD_{\ge1},\cD_{\le0})=0$.
For every $E$ and every integer $b$ there is a triangle
$A\to E\to B\to A[1]$ with $A\in\cD_{\ge b+1}$ and
$B\in\cD_{\le b}$.  Boundedness means that every object lies in
$\cD_{\ge a}\cap\cD_{\le b}$ for some $a\le b$.
The coheart is $\cD_{\ge0}\cap\cD_{\le0}$.
An object has pure co-$t$-degree $b$ if it belongs to
$\cD_{\ge b}\cap\cD_{\le b}$.  The orbit co-$t$-structure is generated
by the objects $\cT[n]\wt{-n}$; explicitly, its nonnegative part is
generated under finite extensions and summands by
$\cT[n]\wt k$ with $n+k\le0$, and its nonpositive part by those
with $n+k\ge0$.

For a closed subset $Z\subset Y$, write
$\cD_Z(Y)=D^b_Z\Coh^\Gamma(Y)$ for complexes whose ordinary
cohomology is set-theoretically supported on $Z$.
For a closed immersion $C\hookrightarrow Y$, the symbol $I_{C/Y}$
denotes its ideal sheaf.  The following are
the geometric inputs from \cite{AHsilting}.

\begin{proposition}[Ambient orbit and support results]\label{prop:ambient}
Let $X$ be a smooth invariant open in $\Lie(G)$ in which $C$ is
closed, and let $u:C\hookrightarrow X$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item If $\cW=I_{C/X}/I_{C/X}^2$, then $\cW$ has Kazhdan weights at
least two.  For $i>0$, every nonzero weight-$c$ exterior coefficient
satisfies
\[
 \wfd_L(\Lambda^i\cW)_c\le i-1,\qquad c\ge2i.
\]
\item The orbit co-$t$-structure induces a bounded co-$t$-structure
on $\cD_C(X)$ for which $u_*$ is co-$t$-exact.  Its coheart is
generated by $u_*\cT[n]\wt{-n}$.
\item The supportive coheart on $D^b\Coh^\Gamma(\cN)$ is
Krull--Schmidt.  Its indecomposable objects are
$\cS_{\cN}(C,\cT)[n]\wt{-n}$, where $\cT$ ranges over indecomposable
weight-zero tilting orbit bundles.  Set
$d_C=\operatorname{codim}_{\cN}C$; this is even because both
$\dim\cN$ and $\dim C$ are even.  The unshifted object has support
$\overline C$.  For the closed immersion
$i_C:C\hookrightarrow\cN\setminus(\overline C\setminus C)$, its
restriction to this open is
\[
 i_{C*}\cT[-d_C/2]\wt{d_C/2}.
\]
Membership in this coheart is characterized by the inequalities
$Lu^*F_X\in D^b\Coh^\Gamma(C)_{\ge0}$ and
$u^!F_X\in D^b\Coh^\Gamma(C)_{\le0}$ at every orbit, where
$F_X$ is the closed pushforward to a smooth ambient neighborhood.
\item For each $\lambda\in\mathbf X_+$, the complex associated with
$T_\lambda$ is one of these supportive complexes, with orbit label
$C(w_\lambda)$.  Its total graded hypercohomology is
$H^\bullet(\bG_1,T_\lambda)$, compatibly with the $R$-action, and
the latter module has ordinary support $Z_\lambda$.
\end{enumerate}
\end{proposition}

Part~(1) is the dual formulation of \cite[Lemma~4.1]{AHsilting},
part~(2) is Proposition~4.6 there, and part~(3) follows from
Lemmas~6.7, 6.10 and Theorem~7.2 there.  Part~(4) is its
Theorem~8.1 and Remark~8.2.  In applying that theorem we use its
antidominant representative $w_0\lambda$; the double cosets
$Wt_{w_0\lambda}W$ and $Wt_\lambda W$ coincide, so their shortest
element is our $w_\lambda$.  A Weyl-filtered orbit bundle belongs to
the nonnegative part: a finite tilting coresolution expresses it
using terms $\cT^i[-i]$, $i\ge0$; see also
\cite[Remark~2.3]{AHsilting}.  Consequently part~(2) gives the
vanishing from a pushed Weyl-filtered source to
$u_*\cT[n]\wt k$ whenever $n+k>0$.

We prove \eqref{eq:geometric-goal} by constructing the required complex
on the reduced orbit closure.

\section{Filtration bounds for normal-cone coefficients}

\begin{lemma}[Finite coresolutions in the source variable]\label{lem:cores}
If $0\to M\to I^0\to\cdots\to I^s\to0$ is exact and
$\wfd_H I^j\le d$ for every $j$, then $\wfd_H M\le d$.
\end{lemma}
\begin{proof}
Put $Q_0=M$, $Q_s=I^s$, and use the exact sequences
$0\to Q_j\to I^j\to Q_{j+1}\to0$ for $0\le j<s$.
The contravariant Ext sequence gives,
for $i>d$,
$\Ext^i(Q_j,\nabla(\nu))\cong\Ext^{i+1}(Q_{j+1},\nabla(\nu))$.
Iterating reaches $\Ext^{i+s}(I^s,\nabla(\nu))=0$.
\end{proof}

In this paragraph $\Phi$ and $\rho$ refer to the root system and
half sum of positive roots of $H$.
Dominance means that $\mu\le\lambda$ when $\lambda-\mu$ is a
nonnegative integral combination of simple roots.  For dominant weights
$\mu,\lambda$, write $\mu\uparrow\lambda$
if there is a sequence from $\mu$ to $\lambda$ in which each step
is a reflection in a hyperplane
$\ip{\nu+\rho}{\alpha^\vee}=mp$, with $\alpha\in\Phi$ and
$m\in\mathbb Z$, and increases the weight in dominance order.
This is the strong-linkage partial order.
Let $b_H(\lambda)$ be the largest number of strict steps in a chain
of dominant weights for this order ending at $\lambda$.
The lower ideal is finite; central torus characters are fixed throughout.  Parker's
highest-weight-category bound \cite[Lemma~2.9 and the discussion before
\S4]{Parker} gives $\wfd\nabla(\lambda)\le b_H(\lambda)$.
The same bound holds for $L(\lambda)$.  Indeed, in
\[
 0\longrightarrow L(\lambda)\longrightarrow\nabla(\lambda)
       \longrightarrow Q\longrightarrow0,
\]
every constituent of $Q$ has chain length at most $b_H(\lambda)-1$.
Induction and the long exact sequence prove the claim.
Thus, for every nonzero finite-dimensional $H$-module $M$,
\begin{equation}\label{eq:linkage-wfd}
 \wfd_H M\le \max_{L(\lambda)\text{ a constituent of }M}b_H(\lambda).
\end{equation}
In a smooth invariant open $X$ of $\Lie(G)$ in which an orbit $C$
is closed, let
\[
 C\xrightarrow{i}Y\xrightarrow{j}X,
 \quad \cW=I_{C/X}/I_{C/X}^2,
 \quad A=\gr_{I_{C/Y}}\cO_Y=\bigoplus_{r\ge0}A_r.
\]
Here $Y$ is a $\Gamma$-stable closed subscheme of $X$ containing $C$, and
both displayed arrows are closed immersions.  The canonical map
$\Sym \cW\twoheadrightarrow A$ is surjective.  The index
$r$ is ordinary ideal-adic degree.  Separately, $c$ denotes the Kazhdan
weight at a chosen orbit point.  These are different gradings.
As in Section~\ref{sec:geometry-inputs}, $L$ denotes the full
reductive centralizer and $H=L^\circ$ its identity component.

\begin{proposition}[Coefficient estimate]\label{prop:H}
For every non-type-$A$ simple $G$ with $p>h_G$, every nilpotent orbit $C$,
every such $Y$, and every $r>0$,
\begin{equation}\label{eq:H}
 \wfd_L(A_r)_c\le c-1
 \quad\text{whenever }(A_r)_c\ne0.
\end{equation}
Here $c\ge2r\ge2$.  The estimate applies to every equivariant quotient of
$\Sym^r\cW$.
\end{proposition}

The positive-weight statement follows from
\cite[Lemma~4.1]{AHsilting}: the ambient normal space has weights at most
$-2$, so $\cW$ has weights at least $2$.  Its other needed consequence, for each nonzero weight-$c$
coefficient, is
\begin{equation}\label{eq:exterior}
 \wfd_L(\Lambda^i\cW)_c\le i-1,
 \qquad c\ge2i\quad(i>0).
\end{equation}
This is the dual normal-space estimate, using the centralizer
good-filtration restriction theorem established in
\cite[Theorem~3.1]{AHsilting}.

\section{Classical groups in arbitrary rank}

Let $H$ be $\mathrm{Sp}_{2n}$, $\mathrm{SO}_{2n+1}$, or
$\mathrm{SO}_{2n}$ in characteristic $p>\max(2,n)$, and let $V$ be its
natural module.  In the orthonormal coordinates
$\lambda=\sum_{i=1}^n\lambda_i\varepsilon_i$, use positive roots
$\varepsilon_i-\varepsilon_j,\varepsilon_i+\varepsilon_j$ for $i<j$,
together with $\varepsilon_i$ in type $B$ and $2\varepsilon_i$ in
type $C$.  Thus dominant integer weights satisfy
$\lambda_1\ge\cdots\ge\lambda_n\ge0$ in $B,C$, and
$\lambda_1\ge\cdots\ge\lambda_{n-1}\ge|\lambda_n|$ in $D$.
Set
\[
 \deg\lambda=\sum_i\lambda_i\quad(B,C),\qquad
 \deg\lambda=\sum_{i<n}\lambda_i+|\lambda_n|\quad(D).
\]
For an arbitrary weight, natural degree means the Weyl-invariant
quantity $\sum_i|\lambda_i|$.  On dominant weights this agrees with
the displayed formulas.  Representations of these matrix groups have
integer weights.  The group $\mathrm{SO}_2$ is a torus, and
$\mathrm{SO}_4$ is treated with its reducible root system $D_2$.

\begin{theorem}[Natural-degree bound]\label{thm:classical}
Let $r\ge0$ be an integer.  If every constituent of a finite-dimensional
$H$-module $M$ has natural degree at most $r$, then
\[
 \wfd_H M\le\max(0,r-1).
\]
\end{theorem}

\begin{proof}
\emph{Exterior powers.}
Put $N=\dim V$.  Since $V$ is tilting, so is $V^{\otimes a}$.
For $a=\min(i,N-i)\le n<p$, the alternating idempotent is defined and
exhibits $\Lambda^aV$ as a tilting summand.  Exterior duality and triviality
of $\det V$ give the same conclusion for every $\Lambda^iV$.

\emph{Polynomial restriction.}
The exterior-bar resolution in \cite[\S2]{TotaroGL} is
\[
 0\to\Lambda^rV\to
 \bigoplus_{\substack{i+j=r\\ i,j>0}}\Lambda^iV\otimes\Lambda^jV
 \to\cdots\to V^{\otimes r}\to\Sym^rV\to0.
\]
Its length is $r-1$, and its terms restrict to tilting $H$-modules.
Tensoring the analogous resolutions for a composition
$r=a_1+\cdots+a_t$ gives a Weyl-filtered resolution of
$\bigotimes_j\Sym^{a_j}V$ of length at most $r-t$.
Injectives in the finite category of degree-$r$ polynomial
$\mathrm{GL}(V)$-modules are summands of sums of these modules, and that
category has finite global dimension \cite{TotaroGL}.  Restrict a finite
injective coresolution and apply Lemma~\ref{lem:cores}.  Therefore
\begin{equation}\label{eq:poly}
 \wfd_H\operatorname{Res} M\le r-1
 \quad(r>0)
\end{equation}
for every degree-$r$ polynomial $\mathrm{GL}(V)$-module $M$.
The exterior-bar sequence is exact for every dimension.  Alternatively,
enlarge $V$ by a space $E$ until $\dim(V\oplus E)\ge r$, and take weight
zero for the torus scaling $E$; this exact operation recovers the stated
sequence on $V$.

\emph{Good restriction and maximal factors.}
The exterior-power criterion for a good-filtration subgroup
\cite[\S2.4.1]{HM} applies to $\mathrm{SL}(V)$ and $H$.
The determinant character of $\mathrm{GL}(V)$ is trivial on $H$,
so the same restriction assertion applies to $\mathrm{GL}(V)$.  Thus
$F=\operatorname{Res}_H\nabla_{\mathrm{GL}(V)}(\lambda)$ has a good
filtration for every partition $\lambda$ of $r$ with at most $n$ parts.
Every label in this filtration has natural degree at most $r$, since every
torus weight of the polynomial module has that bound.

For $B,C$, use the dominant cocharacter $\tau_+=(1,\ldots,1)$.
The weight-$r$ character of $F$ is the single Schur character
$\operatorname{ch}\nabla_{\mathrm{GL}_n}(\lambda)$ on the weight-one
subspace of $V$.  The top-$\tau_+$ character of a costandard $H$-module is
the corresponding Levi Weyl character.  Such characters are independent;
therefore the only degree-$r$ good-filtration factor is
$\nabla_H(\lambda)$, once.

For $D$, use both $\tau_+=(1,\ldots,1)$ and
$\tau_-=(1,\ldots,1,-1)$.  If $\lambda_n>0$, the degree-$r$ factors are
exactly $\nabla_H(\lambda^+)$ and $\nabla_H(\lambda^-)$, each once,
where $\lambda^\pm=(\lambda_1,\ldots,\lambda_{n-1},\pm\lambda_n)$.
They are incomparable.  If $\lambda_n=0$, there is one factor, once.
The same character calculation on the two weight-one subspaces proves this,
including rank two.

These factors are maximal in dominance among all labels of $F$.
The directed Ext property of costandards says
$\Ext^1(\nabla(\sigma),\nabla(\lambda))=0$ unless $\sigma>\lambda$;
see \cite[Proposition~2.1(i)]{Parker} and \cite[\S2.2.4]{HM}.
Thus maximal factors can be moved to the
quotient of a good filtration.  Extensions between the two incomparable
$D$ factors split.  We obtain
\[
 0\to K\to F\to Q\to0,
\]
where $K$ is good filtered in degrees at most $r-1$, and $Q$ is the
desired costandard or the direct sum of the two desired costandards.

\emph{Induction.}
Degree-zero and degree-one costandards are tilting.  For $r\ge2$, induction
gives $\wfd K\le r-2$ and \eqref{eq:poly} gives
$\wfd F\le r-1$.  The exact sequence
\[
 \Ext^{j-1}(K,\nabla(\nu))\to\Ext^j(Q,\nabla(\nu))
                   \to\Ext^j(F,\nabla(\nu))
\]
proves $\wfd Q\le r-1$.

Finally, the integral dominant weights of degree at most $r$ form a finite
saturated ideal: degree is pairing with $\tau_+$ in $B,C$ and the maximum
of pairing with $\tau_\pm$ in $D$.  These cocharacters are dominant.
Induct within this finite dominance ideal to pass from costandards
to simples.  In
$0\to L(\lambda)\to\nabla(\lambda)\to Q\to0$, all constituents
of $Q$ have smaller highest weight.  If $j>\max(0,r-1)$, the exact
sequence
\[
 \Ext^j(\nabla(\lambda),\nabla(\nu))
 \longrightarrow\Ext^j(L(\lambda),\nabla(\nu))
 \longrightarrow\Ext^{j+1}(Q,\nabla(\nu))
\]
has zero outer terms.  Hence every simple in the ideal has the same
bound.  A composition series and extension closure prove the assertion
for $M$.
\end{proof}

\subsection{The embedded classical centralizer}

For a nilpotent skew-adjoint endomorphism $x$, graded Jordan form gives
\[
 V=\bigoplus_d M_d\otimes J_d,
\]
where $J_d$ has weights $-d+1,-d+3,\ldots,d-1$ and $x$ has weight two.
The form on $J_d$ has sign $(-1)^{d-1}$ and that on $M_d$ has the
complementary sign.  The multiplicity-space isometry groups embed
in $G$ through this orthogonal decomposition.

The $x$-commuting endomorphism algebra has grading
\[
 E=E_0\oplus\mathfrak r,\qquad
 E_0=\prod_d\operatorname{End}(M_d),
\]
where $\mathfrak r$ is a nilpotent positive-weight ideal.  Indeed,
$\Hom_{\kk[x]}(J_d,J_f)$ has weights
$d+f-2-2j$ for $0\le j<\min(d,f)$; zero occurs only when $d=f$.
The adjoint involution preserves this grading.  Projection of the isometry
centralizer to $E_0$ has the multiplicity-space section.  Its kernel is
$\{g\in1+\mathfrak r:g^*g=1\}$, scheme-isomorphic via the Cayley maps
\[
 x\longmapsto(1-x)(1+x)^{-1},\qquad
 g\longmapsto(1-g)(1+g)^{-1}
\]
to $\{x\in\mathfrak r:x^*=-x\}$.  The inverses are finite series and $2$ is
invertible.  The kernel is therefore smooth, connected and unipotent.
The reductive identity component is a product of symplectic and special
orthogonal multiplicity groups.  In the special orthogonal case the only
extra relation is $\prod_{d\text{ odd}}\det(g_d)=1$ on components;
the component group is a $2$-group.

Under $p>h_G$, every allowed Jordan length is at most $p$.
For $\mathrm{Sp}_{2n}$ and $\mathrm{SO}_{2n+1}$ this follows from
$h_G=2n$.  For $\mathrm{SO}_{2n}$, an even Jordan length has even
multiplicity, so the largest possible length is $2n-1\le p$.
Realize $J_d=\Sym^{d-1}(\kk^2)$; all nonzero raising coefficients
$1,\ldots,d-1$ are invertible.  The diagonal $\mathrm{SL}_2$ commutes
with the multiplicity Levi and gives the displayed cocharacter.
If $S$ is a maximal torus of that Levi and $M=Z_G(S)$, then $x$ is
distinguished in $M$ and $Z(M)^\circ=S$.  The diagonal $\mathrm{SL}_2$
lies in $[M,M]$.  Thus its cocharacter is associated, as required by the
ambient orbit construction.

Every weight of $V$ has total natural degree at most one.  Since
$\Lie(\mathrm{Sp}(V))\cong\Sym^2V$ and
$\Lie(\mathrm{SO}(V))\cong\Lambda^2V$, every weight of $\cW$ has total
natural degree at most two.  Consequently every constituent of
$(A_r)_c$, as a quotient of $\Sym^r\cW$, has total degree at most
$2r\le c$.  For a product of multiplicity groups, tensoring Weyl
resolutions gives
\[
 \wfd\mathop{\boxtimes}_jL(\lambda_j)
   \le\sum_j\max(0,\deg\lambda_j-1)\le c-1.
\]
If every degree is zero the left side is zero.  Finite extensions and
prime-to-$p$ component invariants give \eqref{eq:H}.
Under a central cover these matrix-group modules belong to the
trivial-kernel-character summand, which is equivalent to the
representation category of the quotient.  This proves Proposition~\ref{prop:H} in all classical
non-type-$A$ cases.

\section{Linkage, residues, and finite affine-face certificates}
\label{sec:faces}

We reduce the exceptional coefficient bounds to finite inequalities
on the faces of a fundamental affine alcove.

Let $\Phi$ be an irreducible root system of rank $l$, with simple
roots $\alpha_1,\ldots,\alpha_l$.  Let $\omega_i$ be the fundamental
weights, characterized by
$\ip{\omega_i}{\alpha_j^\vee}=\delta_{ij}$.
In this section $W$, $W_{\mathrm{aff}}$ and $h$ refer to $\Phi$,
and $b(\lambda)$ is the maximal number of strict steps in a dominant
strong-linkage chain for $\Phi$ ending at $\lambda$.
Write $\rho$ and $\rho^\vee$ for the half sums of the positive roots
and coroots, and $\vartheta^\vee$ for the highest root of the
\emph{coroot} system.  Put
$\vartheta^\vee=\sum_{i=1}^l m_i\alpha_i^\vee$, $m_0=1$;
then $\sum_{i=0}^l m_i=h$.  Define
\[
 n_p(\lambda)=\sum_{\alpha>0}
       \left\lfloor\frac{\ip{\lambda+\rho}{\alpha^\vee}-1}{p}\right\rfloor,
 \quad S_\rho=\sum_{\alpha>0}\ip\rho{\alpha^\vee}.
\]
Use positive residues $r_p(t)\in\{1,\ldots,p\}$, so $r_p(0)=p$, and
put $S_p^+(y)=\sum_{\alpha>0}r_p(\ip y{\alpha^\vee})$.
For rational arguments, use the periodic extension
$r_p(t)=t-p\lceil t/p\rceil+p\in(0,p]$.
Then
\begin{equation}\label{eq:residueidentity}
 pn_p(\lambda)=\ip\lambda{2\rho^\vee}+S_\rho-S_p^+(\lambda+\rho).
\end{equation}

In this section affine Weyl elements act on $y=\lambda+\rho$
by the $p$-dilated linear action $(t_\mu v)y=p\mu+vy$.
The fundamental closed $p$-alcove has affine coordinates
$a_i=\ip y{\alpha_i^\vee}$ for $1\le i\le l$ and
$a_0=p-\ip y{\vartheta^\vee}$, all nonnegative.
Its relative open face $F_J$ is given by $a_i=0$ for $i\in J$
and $a_i>0$ otherwise.  Set
\begin{align*}
 \ell_0(J)&=\min\{\ell(u):u\in W_{\mathrm{aff}},\
       uF_J\text{ lies in the strict dominant chamber}\},\\
 \kappa(J)&=\max(1,\ell_0(J))\qquad(J\ne\varnothing).
\end{align*}
For a dominant $\lambda$, let $y$ be the unique point of
$W_{\mathrm{aff}}(\lambda+\rho)$ in the fundamental closed alcove,
and put $J=\{i:a_i(y)=0\}$.  The weight is called regular if
$J=\varnothing$, and singular otherwise.
The strong-linkage/Bruhat comparison for shortest face-coset representatives
is \cite[Appendix~I, (9.2) and Theorem~9.6]{PS}.  The length of the
shortest incident alcove at $\lambda+\rho$ is $n_p(\lambda)$: the
hyperplanes through the endpoint are excluded.  Since the point is
strictly dominant, all incident alcoves are dominant.  Thus
\[
 b(\lambda)\le n_p(\lambda)-\ell_0(J).
\]
Let $s_0$ be the affine reflection in the wall $a_0=0$.
There is also a one-step loss for every singular orbit with $n_p>0$.
A chain of $n_p$ steps would have representative lengths
$0,1,\ldots,n_p$.  A dominant length-zero point has no finite-wall
coordinate zero, so singularity puts it on the affine top wall.
The sole length-one dominant alcove is $s_0$ of the fundamental alcove,
and $s_0$ fixes that point.  A strict second member is impossible.
Consequently
\begin{equation}\label{eq:singularchain}
 b(\lambda)\le n_p(\lambda)-\kappa(J)\quad(n_p>0),
 \qquad b(\lambda)=0\quad(n_p=0).
\end{equation}

\subsection{Regular residues}

For a root system $\Psi$, let
$\operatorname{Inv}(w)=\{\beta\in\Psi^+:w^{-1}\beta\in-\Psi^+\}$,
and let $\operatorname{ht}_\Psi(\sum_i b_i\alpha_i)=\sum_i b_i$.
Define $A_\Psi(w)=\sum_{\beta\in\operatorname{Inv}(w)}
\operatorname{ht}_\Psi(\beta)$.
For simply-laced $\Phi$, normalize roots to squared length two.  Then
\begin{equation}\label{eq:atomic}
 2A_\Phi(w)\le h\ell(w).
\end{equation}
The root-frame operator $\sum_{\alpha>0}\alpha\otimes\alpha$ is
$W$-invariant, hence scalar on the irreducible reflection representation.
Its trace is $2|\Phi^+|=lh$, so it equals $h\operatorname{id}$.
For $v=\rho-w\rho=\sum_{\alpha\in\operatorname{Inv}(w)}\alpha$,
Weyl invariance of the norm gives
$\|v\|^2=2(\rho,v)=2A_\Phi(w)$.  Cauchy--Schwarz gives
\[
 \|v\|^4
 =\Bigl(\sum_{\alpha\in\operatorname{Inv}(w)}(v,\alpha)\Bigr)^2
 \le\ell(w)\sum_{\alpha>0}(v,\alpha)^2
 =h\ell(w)\|v\|^2.
\]
For $v\ne0$, divide by $\|v\|^2$; for $v=0$ the inequality is immediate.

The same inequality holds in $B_n,C_n$.  For this calculation choose
positive roots $e_j-e_i,e_j+e_i$ for $i<j$, together with $e_i$
in $B_n$ and $2e_i$ in $C_n$.  Then
$\rho_C=(1,2,\ldots,n)$ and $\rho_C^\vee=(\tfrac12,\tfrac32,\ldots,n-\tfrac12)$.
Write $a=(a_1,\ldots,a_n)=w\rho_C$; its absolute entries are
$1,\ldots,n$.  Since $\rho_C$ is regular, this identifies signed
tuples with Weyl elements; we evaluate $\ell$ and $A_C$ on tuples
through this identification.  Put
\[
 I(a)=\#\{i<j:a_i>a_j\},\quad N(a)=\sum_{a_i<0}|a_i|,
 \quad Q(a)=\sum_i i^2-\sum_iia_i.
\]
Counting positive roots sent to negative roots gives $\ell=I+N$:
the roots $e_j-e_i$ contribute $I$, and the negative coordinate
roots together with the roots $e_j+e_i$ contribute $N$.
Also
$A_C=(\rho_C-w\rho_C,\rho_C^\vee)=Q-N$.
Delete the entry of absolute value $n$, in position $j$, to obtain
$b=(b_1,\ldots,b_{n-1})$, and put $S=\sum_{i=j}^{n-1}b_i$.
Insertion of $+n$ increases $\ell$ by $n-j$ and changes $A_C$ by
$n(n-j)-S$.  Insertion of $-n$ increases $\ell$ by $n+j-1$ and changes
$A_C$ by $n(n+j-1)-S$.  In either case,
\[
 n\ell(a)-A_C(a)
 =(n-1)\ell(b)-A_C(b)+\ell(b)+\sum_{i=j}^{n-1}b_i.
\]
The sum over the suffix is at least $-N(b)$: including all negative
entries makes the sum no larger, and positive entries only increase it.
Thus the last two terms are at least $I(b)$, proving the claim
inductively.  For the dual root systems, invariance of the pairing gives
\[
 A_B(w)=\ip{\rho_B-w\rho_B}{\rho_B^\vee}
       =\ip{\rho_B}{\rho_B^\vee-w^{-1}\rho_B^\vee}
       =A_C(w^{-1}).
\]
This proves the other case as well.

An integral regular point $y$ in the fundamental $p$-alcove has
all affine coordinates at least one.  Thus
$y=\rho+(p-h)z$, with
$\ip z{\alpha_i^\vee}\ge0$ and $\ip z{\vartheta^\vee}\le1$.
For a positive coroot $\beta$, its contribution to $S_p^+(wy)$
is $\ip y\beta$ if $w\beta>0$ and $p-\ip y\beta$ if $w\beta<0$.
Summing gives
\[
S_p^+(wy)-S_\rho
 =h\ell(w)-2A_{\Phi^\vee}(w^{-1})
 +(p-h)\bigl(\ell(w)+\ip z{2w^{-1}\rho^\vee}\bigr).
\]
The atomic-height term uses the coroot system, because the residues are
coroot pairings; apply \eqref{eq:atomic} to $\Phi^\vee$.
The last bracket equals
\[
 \sum_{\substack{\beta\in(\Phi^\vee)^+\\w\beta>0}}\ip z\beta
 +\sum_{\substack{\beta\in(\Phi^\vee)^+\\w\beta<0}}
       (1-\ip z\beta)\ge0,
\]
because every positive-coroot pairing with $z$ lies in $[0,1]$.  This proves $S_p^+(y)\ge S_\rho$ for every regular
integral point in these types.  Translation by $p$ times the root lattice
does not change residues.

For $F_4$, exact enumeration of all $1152$ Weyl elements in the coroot
system verifies \eqref{eq:atomic}.  For $G_2$, we verify the residue
bound directly.
At $p=7$ the only integral point in the fundamental alcove is $\rho$,
and all $12$ inequalities $7\ell(w)-2A_{\Phi^\vee}(w)\ge0$ hold.
At $p=8$ all three vertices of the unit-alcove relaxation give nonnegative
residue differences for every $w$; monotonicity of each rootwise summand
extends this to $p\ge8$.  These finite checks are performed by the
accompanying verifier.  Thus for all types and all regular $\lambda$,
\begin{equation}\label{eq:regularheight}
 \wfd L(\lambda)\le b(\lambda)\le n_p(\lambda)
       \le\left\lfloor\frac{\ip\lambda{2\rho^\vee}}p\right\rfloor.
\end{equation}

\subsection{All singular points reduce to a finite list}

For a nonempty proper $J$, put $I=\{0,\ldots,l\}\setminus J$.
An integral point of $F_J$ has affine coordinates $a_i=0$ on $J$ and
$a_i\ge1$ on $I$.  These inequalities define a rational simplex whose
vertices are
\begin{equation}\label{eq:vertices}
 y_{J,k}(p)=\sum_{i\in I,\ i>0}\omega_i
 +\frac{p-\sum_{i\in I}m_i}{m_k}\omega_k,
 \quad k\in I,\quad\omega_0=0.
\end{equation}
For $p\ge h+1$ every vertex remains in the relative interior of the same
original face.  A positive-coroot pairing on that face is identically
$0$, identically $p$, or strictly between them.  Endpoint residues are
always $p$.  For each finite Weyl element $w$, $S_p^+(wy)$ is therefore
affine on this simplex.  On a vertex ray, the nonendpoint slopes are
$u$ or $1-u$, where $0\le u\le1$; the endpoint slope is one.
Hence $S_p^+(wy_{J,k}(p))+p\kappa(J)$ is nondecreasing in $p$.

For $D\ge0$, checking
\begin{equation}\label{eq:defect}
 S_{p_0}^+(w y_{J,k}(p_0))+p_0\kappa(J)\ge S_\rho-D
\end{equation}
at one $p_0\ge h+1$, for all required faces, vertices and finite $w$,
proves the same inequality for every $p\ge p_0$ and every integral
singular point.  Equations \eqref{eq:residueidentity} and
\eqref{eq:singularchain} imply
\begin{equation}\label{eq:allheight}
 \wfd L(\lambda)\le
 \left\lfloor\frac{\ip\lambda{2\rho^\vee}+D}{p}\right\rfloor
 \quad\text{for every dominant integral }\lambda.
\end{equation}

\subsection{Exact computation of face corrections}

Only $\ell_0(J)<N_0=\lceil S_\rho/p_0\rceil$ needs to be determined;
otherwise $p\kappa\ge S_\rho$ is automatic.  Enumerate dominant
alcoves by right-simple-reflection breadth-first search.  Dominant alcoves correspond to minimal representatives in
$W\backslash W_{\mathrm{aff}}$.  Prefixes of a reduced expression
of such a representative are again minimal: if finite left
multiplication shortened a prefix, it would shorten the whole element.
Thus the enumeration is complete.

At scale $h$, the regular point $\rho$ identifies each alcove.
In fundamental-weight coordinates write $u_p(y)=My+p\gamma$ and
let $z=u_h(\rho)$.  Then
$\gamma=(z-M\rho)/h$.  The $i$th finite chamber wall pulls back to
\[
 \gamma_i a_0+\sum_{j=1}^l(M_{ij}+\gamma_i m_j)a_j.
\]
On a dominant alcove all these coefficients are nonnegative integers.
The face $uF_J$ is strictly dominant exactly when, for every finite wall,
the support of this coefficient vector is not contained in $J$.
This checks every face.  A face first meeting the strict dominant
chamber at length at least $N_0$ is assigned that lower bound,
which suffices.  The checker also recomputes every edge
length by the affine hyperplane count.

\subsection{Exact lower-bound certificates}\label{subsec:certificates}

Most vertices satisfy \eqref{eq:defect} by the rootwise bound
\[
 S_p^+(wy)\ge\sum_{\alpha>0}l_p(\ip y{\alpha^\vee}),\qquad
 l_p(t)=\begin{cases}\min(t,p-t)&0<t<p,\\p&t=0\text{ or }p.\end{cases}
\]
For the remaining vertices, number the positive coroots
$\gamma_1,\ldots,\gamma_N$.  For a finite Weyl element $w$, let
$z_i=1$ if $w\gamma_i$ is negative and $z_i=0$ otherwise.
Put $z=(z_1,\ldots,z_N)$, and let $e_i$ be the standard basis of
$\mathbb Q^N$.  Index by $t$ the triples $(i,j,k)$ with
$\gamma_i+\gamma_j=\gamma_k$.
Every addition $\gamma_i+\gamma_j=\gamma_k$ gives
\[
 v_t\cdot z\ge0,\qquad v_t=e_i+e_j-e_k,
 \qquad 0\le z_i\le1.
\]
Indeed, if both $\gamma_i$ and $\gamma_j$ remain positive under a Weyl
element, then their sum remains positive.  The residue objective has
the form $c_0+c\cdot z$.  For any nonnegative rational multipliers
$q_t$, put $r=c-\sum_tq_tv_t$.  Then
\begin{equation}\label{eq:dualcert}
 c\cdot z=\sum_tq_t(v_t\cdot z)+r\cdot z
       \ge\sum_i\min(0,r_i).
\end{equation}
Thus a list of exact rational multipliers is a directly checkable
lower-bound certificate.  The checker regenerates roots and vertices,
validates each root addition, checks coverage, and recomputes this
identity using rational arithmetic.

The finite bounds used below are
\begin{center}
\begin{tabular}{lrrrrrr}\toprule
Type&$p_0$&Faces&Automatic&Vertices&Rational certificates&$D$\\\midrule
$E_6$&13&126&82&210&0&14\\
$E_7$&19&254&170&457&0&58\\
$E_8$&31&510&338&1034&37&128\\\bottomrule
\end{tabular}
\end{center}
Here ``automatic'' means that $p_0\kappa(J)\ge S_\rho$.
The $E_6$ and $E_7$ rows use only the rootwise bound.  In the $E_8$
row it suffices to certify the $37$ vertices for which the rootwise
lower bound for $S_{p_0}^+(wy)+p_0\kappa(J)-S_\rho$ is less than
$-128$.  Formula~\eqref{eq:dualcert} verifies the required
improvement at every one of them.  Appendix~\ref{app:verification}
specifies all root data, the enumeration, and the rational certificates.

The same finite reduction gives $D=0$ for $E_6$ at $p_0=17$ and
for $E_7$ at $p_0=29$, using respectively $161$ and $275$ vertices
and the rootwise bound alone.  For singular $F_4,G_2$, enumeration
of the respective finite Weyl groups at the $41$ and $6$ required
vertices gives $D=0$ for every $p>h$.

\section{Exceptional origin and nonzero centralizers}

\subsection{The origin: combining norm and height}\label{subsec:origin}

\begin{proposition}\label{prop:origin}
Let $\theta$ be the highest root of an exceptional simple group $G$.
Let $d\ge1$ be an integer.  For $p>h_G$, every finite-dimensional
$G$-module $M$ whose simple constituents have highest weights
$\lambda\le d\theta$ satisfies
$\wfd_G M\le2d-1$.
\end{proposition}
\begin{proof}
For $F_4,G_2$, \eqref{eq:allheight} with $D=0$ gives
$\wfd L(\lambda)\le2d-1$, since
$\ip\lambda{2\rho^\vee}\le2d(h-1)<2dp$.

For $E_6,E_7,E_8$, dominant linked weights $\lambda>\nu$ satisfy
\[
 \|\lambda+\rho\|^2-\|\nu+\rho\|^2\in2p\mathbb Z_{>0}.
\]
Indeed, write $\lambda+\rho=w(\nu+\rho)+p\gamma$ with
$\gamma$ in the root lattice.  The difference is
\[
 2p\bigl(w(\nu+\rho),\gamma\bigr)+p^2\|\gamma\|^2.
\]
The first pairing is integral and the simply-laced root lattice is even,
so the difference belongs to $2p\mathbb Z$.
It is positive because it also equals
$(\lambda-\nu,\lambda+\nu+2\rho)$, where $\lambda-\nu$ is a
nonzero sum of positive roots and $\lambda+\nu+2\rho$ is strictly
dominant.  Summing over a linkage chain gives
\[
 b(\lambda)\le
 \left\lfloor\frac{\|\lambda\|^2+2(\lambda,\rho)}{2p}\right\rfloor.
\]
Since $\lambda\le d\theta$, pairing the positive-root sum
$d\theta-\lambda$ with the dominant vector $d\theta+\lambda+2\rho$
gives
$\|\lambda\|^2+2(\lambda,\rho)
\le\|d\theta\|^2+2(d\theta,\rho)=2d^2+2d(h-1)$.
Hence
\begin{equation}\label{eq:norm}
 \wfd L(\lambda)\le\left\lfloor\frac{d(d+h-1)}p\right\rfloor
                  \le2d-1\quad(1\le d\le2p-h).
\end{equation}
For larger degrees, \eqref{eq:allheight} gives $\wfd\le2d-1$ whenever
$D<2d(p-h+1)$.  Taking the simpler sufficient constants
$D=14,58,128$, the two ranges at the smallest modulus are
\begin{center}
\begin{tabular}{lrrr}\toprule
Type&$D$&Norm covers $d\le$&Height covers $d\ge$\\\midrule
$E_6$&14&14&4\\
$E_7$&58&20&15\\
$E_8$&128&32&33\\\bottomrule
\end{tabular}
\end{center}
As $p$ increases the first range grows and the second starts earlier.
The ranges overlap for $E_6,E_7$ and are adjacent for $E_8$.
Thus every positive degree and every $p>h$ is covered.  Apply
\eqref{eq:linkage-wfd} and finite-extension closure to finish.
\end{proof}

At the zero orbit, $\cW=\Lie(G)^*$, the Kazhdan degree is $c=2r$, and
every constituent of a quotient of $\Sym^r\cW$ has highest weight at most
$r\theta$.  Proposition~\ref{prop:origin} proves \eqref{eq:H} there.

\subsection{An embedded weight-height bound}

\begin{lemma}\label{lem:heighttransfer}
Let $x$ be nilpotent in simple $G$ with $p>h_G$, let $\tau$ be associated,
and let $H=(Z_G(x)\cap Z_G(\tau))^\circ$.  Choose a maximal torus
and positive roots for $H$, and let $\rho_H^\vee$ be half the sum of
its positive coroots.  Every $H$-weight $\eta$ of $\Lie(G)$ satisfies
\[
 |\ip\eta{2\rho_H^\vee}|\le2(h_G-1).
\]
\end{lemma}
\begin{proof}
We use the embedded mixed-characteristic construction of Cotner \cite[Corollary~5.6, Lemmas~5.1 and~5.7, Theorem~5.8]{Cotner},
in version~3 dated 2 July 2026.  Start with the special-fiber pair
$(x,\tau)$.  The Bala--Carter Levi and degree-two Richardson lifting in
the proof of Corollary~5.6 give a pure fiberwise nilpotent section over a
mixed-characteristic discrete valuation ring $\mathcal R$, after
faithfully flat local extensions.  Purity here means that the
centralizer dimension is constant on the fibers.
For a group $K$ containing the image of $\tau$, write $P_K(\tau)$ for
the subgroup of $g\in K$ such that $\lim_{z\to0}\tau(z)g\tau(z)^{-1}$
exists.  More explicitly, lift a Bala--Carter Levi $M$, its distinguished
cocharacter parabolic $P_M(\tau)$, and $\tau$ in the split root datum,
denoting the lifted cocharacter by $\tau_{\mathcal R}$.
Choose a lift $x_{\mathcal R}$ of $x$ in the free degree-two module of
$\Lie(M_{\mathcal R})$.
The section $x_{\mathcal R}$ belongs to the Lie algebra of the
unipotent radical of $P_M(\tau)$ in both fibers.  Upper semicontinuity
of stabilizer dimension shows that its generic parabolic orbit has dimension
at least the special Richardson orbit, hence is Richardson as well.
Distinguishedness of the parabolic persists with the root datum, so the
lifted cocharacter is associated in both fibers.  Write $\Lie(G)(\tau,a)$ for the subspace on which
$\operatorname{Ad}\tau(z)$ acts by $z^a$.  The associated-cocharacter
formula
\[
 \dim Z_G(x)=\dim P_G(\tau)
             -\dim\bigoplus_{n\ge2}\Lie(G)(\tau,n)
\]
then makes the centralizer dimension constant and the section pure.
The associated cocharacter lifts after the indicated strictly henselian
extension.  Theorem~5.8 then supplies the embedded reductive group scheme
\[
 H_{\mathcal R}=(Z_{G_{\mathcal R}}(x_{\mathcal R})\cap Z_{G_{\mathcal R}}(\tau_{\mathcal R}))^\circ\subset G_{\mathcal R}.
\]
Its special fiber is $H$, up to conjugacy.  The center and
fundamental-group hypotheses hold after the usual central cover when
$p>h_G$.

Choose a split torus and Borel of $H_{\mathcal R}$ after a further allowed extension,
and put $\psi=2\rho_H^\vee$.  The $\psi$-weight direct summands of
the finite free module $\Lie(G_{\mathcal R})$ are finite free, so the occurring
weights are the same in the two fibers.  In characteristic zero,
$\psi$ is the diagonal principal $\mathrm{SL}_2$ cocharacter of the
simple factors of $H$ (the map is trivial if $H$ is a torus).  Its
composite into $G$ has dominant weighted Dynkin labels in $\{0,1,2\}$.
To check the upper bound, suppose the label at a simple root
$\alpha_i$ exceeds two.  Then the degree-two and degree-minus-two
vectors $e,f$ of the $\mathfrak{sl}_2$-triple belong to the derived
Lie algebra of the Levi obtained by deleting $\alpha_i$.
Write $[e,f]=\sum_{j\ne i}c_j\alpha_j^\vee$.
Dominance and nonnegativity of the inverse Cartan matrix of each
Levi component give $c_j\ge0$.  But then
\[
 \alpha_i([e,f])=\sum_{j\ne i}c_j
       \ip{\alpha_i}{\alpha_j^\vee}\le0,
\]
contrary to the positive label at $\alpha_i$.
Integrality gives the three possible labels.
Every $G$-root therefore has
$\psi$-weight of absolute value at most $2(h_G-1)$.  Constancy of the
weight summands transfers this to the special fiber.
\end{proof}

Since $\cW$ is an $H$-subquotient of $\Lie(G)^*$, every highest weight
$\eta$ of a simple constituent of $(A_r)_c$ satisfies
\begin{equation}\label{eq:weightH}
 \ip\eta{2\rho_H^\vee}\le2r(h_G-1)\le c(h_G-1).
\end{equation}
Every subquotient has the same weight bound.

\subsection{Every possible proper exceptional centralizer}\label{sec:proper-centralizers}

If $x\ne0$, then $\rk(H_{\der})\le\rk(G)-1$.
In the adjoint quotient, the nontrivial cocharacter $\tau$ centralizes
$H$.  Were $H_{\der}$ full rank, its maximal torus would be a maximal
torus of $G$, and its roots would span the rational character space.
A cocharacter centralizing them all would be zero, contradicting its
weight-two action on $x$.

Thus one may cover all possible factors by the larger list of root systems
of ranks at most $1,3,5,6,7$ for ambient $G_2,F_4,E_6,E_7,E_8$.
The face calculation of Section~\ref{sec:faces} gives the following
all-weight bounds \eqref{eq:allheight}:
\begin{center}
\begin{tabular}{p{105mm}r}\toprule
Factors and characteristic threshold&$D$\\\midrule
$A_1$, $p\ge7$&0\\
$A_n$ ($n\le5$), $B_n,C_n$ ($2\le n\le4$),
$D_n$ ($4\le n\le5$), $p\ge13$&0\\
$B_5,C_5$, $p\ge13$&3\\
$A_6,C_6,D_6$, $p\ge19$&0\\
$B_6$, $p\ge19$&3\\
$A_7,B_7,C_7,D_7$, $p\ge31$&0\\
$F_4,G_2$, $p>h$; $E_6$, $p\ge17$; $E_7$, $p\ge29$&0\\\bottomrule
\end{tabular}
\end{center}
The classical rows comprise $24$ type/threshold pairs and $1264$
vertices.  The rootwise lower bound for
$S_p^+(wy)+p\kappa(J)-S_\rho$ proves all of them.  Its only negative
minima are $-3$ for $B_5$ at $13$, $-3/2$ for $C_5$ at $13$,
and $-2$ for $B_6$ at $19$; the common upper bound on the defects
is therefore $3$.

The exceptional factor thresholds suffice by rank: $E_6$ can first
occur in ambient $E_7$, where $p\ge19$, and $E_7$ can first occur
in ambient $E_8$, where $p\ge31$.  An $E_8$ factor cannot occur.
Each factor with nonzero defect has rank at least five.  Since the
total semisimple rank is at most seven, at most one such factor occurs.
After a central isogeny, tensor Weyl resolutions across the factors;
torus characters contribute filtration dimension zero.  The exact
character-summand decomposition for the diagonalizable kernel
identifies the relevant Ext groups.  Consequently
\begin{equation}\label{eq:properheight}
 \wfd_H L(\eta)\le
 \left\lfloor\frac{\ip\eta{2\rho_H^\vee}+3}{p}\right\rfloor.
\end{equation}
Combining \eqref{eq:weightH} with $c\ge2$ gives
\[
 cp-\bigl[c(h_G-1)+3\bigr]\ge2c-3>0.
\]
Every constituent therefore has Weyl filtration dimension at most
$c-1$.  A composition series gives the same bound for $(A_r)_c$.

Finally, the full reductive centralizer has prime-to-$p$ component group
by \cite[Theorem~5.8(4)]{Cotner}.  Its costandards restrict to sums of
connected costandards and
\[
 \Ext_L^i(M,N)
 =\Ext_H^i(M,N)^{L/H}.
\]
Exactness of component invariants transfers the bound.  This completes
the proof of Proposition~\ref{prop:H} in exceptional types.

\section{A finite Rees--Koszul filtration}
\label{sec:Rees}

Retain $C\xrightarrow{i}Y\xrightarrow{j}X$ and put $u=ji$,
$B=\Sym_{\cO_C}\cW$ and $I=I_{C/Y}$.  For an equivariant orbit
vector bundle $Q$ define
\[
 K_Q=\Cone(Lj^*u_*Q\longrightarrow i_*Q)[-1].
\]

\begin{lemma}[Finite Rees--Koszul filtration]\label{lem:Rees}
The object $K_Q$ has a finite extension filtration whose pieces are
$i_*E_r(Q)$ for finitely many $r>0$, where
\[
 E_r(Q)^{-i}=A_{r-i}\otimes\Lambda^i\cW\otimes Q
 \quad(0\le i\le\rk \cW),\qquad A_s=0\ (s<0).
\]
The differential is the normal-cone Koszul differential.
\end{lemma}

\begin{proof}
Use the canonical extended Rees deformations
$D_CY\hookrightarrow D_CX\to\mathbb A^1_t$, with rings
$\cO_X[t,I_{C/X}t^{-1}]$ and $\cO_Y[t,I_{C/Y}t^{-1}]$.
The parameter has Rees degree $-1$.  Their zero fibers are
$\Spec_C A\hookrightarrow\Spec_C B$, and their unit fibers are
$Y\hookrightarrow X$.  There is a closed immersion
$C\times\mathbb A^1\hookrightarrow D_CY$.

Since $C\subset X$ is a smooth closed immersion, $D_CX$ is smooth over
$\mathbb A^1$: in an \'etale coordinate chart it replaces the normal
coordinates $x_i$ by $t u_i$.  Moreover $D_CX$ is affine over the
quasi-affine $X$, so it is quasi-affine.  Its trivial line bundle is ample
and equivariantly linearized.  Thomason's equivariant resolution criterion
in \cite[Theorem~2.1(1)]{TotaroRes} supplies vector-bundle surjections
for $\Gamma$ times the Rees torus.  Iterating on kernels terminates in a
locally free syzygy because the underlying scheme is regular of finite
dimension.  This gives a bounded equivariant vector-bundle resolution of
the pushforward of $Q\boxtimes\cO_{\mathbb A^1}$.

Tensor the resolution with $\cO_{D_CY}$ and take the augmentation cocone.
Every term is flat over $\kk[t]$: an extended Rees ring embeds in a
Laurent extension and is torsion free over $\kk[t]$, and the target is
flat as well.  Its unit fiber is a bounded coherent complex $P$ representing
$K_Q$.

A finite graded Rees module $\mathcal M$ with $t$ injective embeds
into $M[t,t^{-1}]$, where $M=\mathcal M/(t-1)\mathcal M$.  Set
$F^rM=\{m:mt^{-r}\in\mathcal M_r\}$.  If homogeneous generators have degrees
$d_q$ and unit-fiber images $m_q$, then locally
\[
 F^rM=\sum_q I^{\max(r-d_q,0)}m_q.
\]
Thus the terms are coherent, $F^rM=M$ for $r\ll0$,
$IF^rM\subset F^{r+1}M$, and equality holds for $r\gg0$.
Termwise this gives a good filtration of $P$.

The target of the original resolution is $\kk[t]$-flat.
Induction through its short exact sequences of syzygies shows that
every syzygy is $\kk[t]$-flat.  Specialization at $t=0$ therefore
remains exact.  Its derived tensor and augmentation identify
\[
 \gr_FP\simeq\Cone(A\otimes_B^LQ\longrightarrow Q)[-1].
\]
The canonical zero-section Koszul resolution of $Q$ over $B$ gives exactly
the stated degree-$r$ complex in the graded equivariant derived
category.  The augmentation cancels the degree-zero copy of $Q$;
negative degrees vanish.

Because $A$ is a finite graded $B$-module, each
$\Tor_i^B(A,\cO_C)$ is finite.  Let $d$ be the Koszul differential
and let $h_v$ denote exterior multiplication by the generator
corresponding to a normal variable $v$.  Then $dh_v+h_vd=v$.
Thus every normal variable acts by zero
on $\Tor_i^B(A,\cO_C)$, which is finite graded over $\cO_C$.
There are finitely many homological degrees and a finite affine cover
of $C$.  Finite homogeneous generating sets on this cover give
$N\ge0$ above every nonzero ordinary degree, uniformly for all $i>0$.  Hence $\gr_F^rP$ is acyclic for $r>N$.

For $m>N+1$, put $Q_m=F^{N+1}P/F^mP$.
Its finite filtration has acyclic graded pieces, so $Q_m$ is acyclic.
After forgetting equivariance and working on an affine open, the
degreewise surjective transition maps give
\[
 0\longrightarrow\varprojlim\nolimits_m^{\,1}H^{q-1}(Q_m)
 \longrightarrow H^q(\varprojlim_m Q_m)
 \longrightarrow\varprojlim_m H^q(Q_m)\longrightarrow0.
\]
Both outer terms vanish.  Choose $r_0\ge N+1$ so that
$F^{r+1}P=IF^rP$ for $r\ge r_0$.
For $q\ge0$ one has
\[
 I^{q+r_0-N-1}F^{N+1}P
 \subset F^{q+r_0}P=I^qF^{r_0}P
 \subset I^qF^{N+1}P.
\]
Thus this filtration and the ideal-adic filtration of $F^{N+1}P$
are cofinal.  The inverse limit is its ideal-adic completion.
Away from $C$, the ideal is the unit ideal and every filtration term
equals $P$; its cohomology there is zero.  Thus the coherent cohomology
of the tail is supported on $C$ and killed by a power of the ideal.
Noetherian completion is exact on finite modules and acts as the identity
on such torsion modules \cite{StacksCompletion}.  Vanishing of the
completed tail forces the original tail to be acyclic.

Consequently $P/F^{N+1}P$ represents $K_Q$.  Removing the finitely many
acyclic lower-degree pieces gives the finite representative
\[
 F^1P/F^{N+1}P\simeq K_Q.
\]
The exact faithful forgetful functor detects acyclicity, so the
finite filtration is equivariant.  Since $C$ is homogeneous, its
equivariant coherent coefficient sheaves $A_r$ are vector bundles.
\end{proof}

\section{Strict adjunction estimates and local corrections}
\label{sec:correction}

In this section and Section~\ref{sec:reducedsource}, assume that $G$
is simple and not of type $A$.
Retain the notation of Section~\ref{sec:geometry-inputs}.
The unipotent radical of the stabilizer has strictly positive
Kazhdan weights.  The decreasing filtration by
Kazhdan weights at least $c$ is stable, and the unipotent radical acts
trivially on its associated graded.

\begin{lemma}[The strict finite presentation]\label{lem:strict}
If $Q$ is a weight-zero Weyl-filtered module of the reductive stabilizer,
inflated with trivial unipotent action, then $K_Q$ is a finite extension
of objects
\begin{equation}\label{eq:F}
 i_*Q_s[\ell]\wt{-c},\qquad \ell\ge0,\qquad c\ge\ell+1,
\end{equation}
where each $Q_s$ is Weyl filtered.
\end{lemma}
\begin{proof}
Apply the Kazhdan-weight filtration and the bounded-complex filtration to
Lemma~\ref{lem:Rees}.  A term is $M[i]\wt{-c}$, where
\[
 M=(A_a)_{c_1}\otimes(\Lambda^i\cW)_{c_2}\otimes Q,
 \quad a+i=r>0,\quad c=c_1+c_2.
\]
By \eqref{eq:H}, \eqref{eq:exterior}, and tensor subadditivity, a Weyl
resolution length $m$ satisfies
\[
\begin{array}{c|c|c}
 &m\text{ at most}&c-i-m\text{ at least}\\\hline
 a>0, i>0&c_1+i-2&2\\
 a=0, i>0&i-1&1\\
 a>0, i=0&c-1&1.
\end{array}
\]
A left Weyl-filtered resolution places its terms at shifts $[s]$,
$0\le s\le m$.  Thus $\ell=i+s\ge0$ and $c\ge\ell+1$.
\end{proof}

\subsection{Presilting and reflection}

Suppose
\[
 \Hom_Y(i_*Q,i_*T'[n]\wt k)\ne0,\qquad n+k>0,
\]
where $Q$ is Weyl filtered and $T'$ is weight-zero tilting, both with
the stated trivial unipotent action.  Choose $n$ minimal among
all such choices; $n\ge0$ since both unshifted objects are sheaves.
Ambient orbit vanishing \cite[Proposition~4.6]{AHsilting} and adjunction
give
\[
 \Hom_Y(Lj^*u_*Q,i_*T'[n]\wt k)=0.
\]
The triangle $K_Q\to Lj^*u_*Q\to i_*Q\to$ and
\eqref{eq:F} then force a nonzero group
\[
 \Hom_Y(i_*Q_s,i_*T'[n-\ell-1]\wt{k+c}).
\]
Here $n-\ell-1<n$ and
$(n-\ell-1)+(k+c)\ge n+k>0$, a contradiction.
In particular the objects $i_*T[n]\wt{-n}$ form a presilting family:
the Hom from any member to a positive cohomological shift of any
other member vanishes.  Indeed,
\[
 \Hom(i_*T[a]\wt{-a},i_*T'[b]\wt{-b}[m])
 =\Hom(i_*T,i_*T'[b+m-a]\wt{a-b}),
\]
whose two indices sum to $m>0$.

They generate $\cD_C(Y)$ as follows.  Each coherent cohomology sheaf
of an object of $\cD_C(Y)$ is killed by a power of $I_{C/Y}$.
Its ideal-adic filtration has finitely many quotients $i_*M$, with
$M$ an equivariant orbit bundle.  The Kazhdan filtration reduces $M$
to modules for $L$.  Their finitely many highest weights lie in a
finite highest-weight subcategory, whose derived category is generated
by its tilting objects.  Ordinary truncation triangles then give the
required generation of $\cD_C(Y)$.  By \cite[\S2]{AHsilting}, the
presilting family defines a bounded co-$t$-structure.
Weyl-filtered orbit bundles belong to its nonnegative part by finite
tilting coresolutions, and their allowed shifts generate that part.

Equation \eqref{eq:F} gives $K_Q\in\cD_C(Y)_{\ge1}$.
To extend this estimate functorially, use the standard derived
enhancement.  The counit cocone on an object $E$ is the derived tensor
product of $E$ with the bimodule
\[
\mathcal K_j=\Cone\bigl(\cO_Y
       \mathbin{\mathop\otimes^L}_{\cO_X}\cO_Y
       \longrightarrow\cO_Y\bigr)[-1].
\]
It is an exact functor and preserves direct summands.  Applying the
estimate to the diagonal tilting generators, and then to their shifts,
extensions and summands, proves
\begin{equation}\label{eq:strict-functor}
 \Cone(Lj^*j_*E\to E)[-1]\in\cD_C(Y)_{\ge b+1}
 \quad\text{if }E\in\cD_C(Y)_{\ge b}.
\end{equation}
Closed pushforward is co-$t$-exact on these supported categories,
because it takes their explicit coheart generators to those in $X$.

Derived pullback satisfies
\[
 Lj^*\bigl(\cD_C(X)_{\ge b}\bigr)\subset\cD_C(Y)_{\ge b}.
\]
For a generator $u_*Q$ of the nonnegative part, the triangle
$K_Q\to Lj^*u_*Q\to i_*Q\to$ has outside terms in
$\cD_C(Y)_{\ge1}$ and $\cD_C(Y)_{\ge0}$, so its middle term lies in
$\cD_C(Y)_{\ge0}$.  Exactness, finite extensions, summands and shifts
give the displayed inclusion.

For a class of objects $\mathcal A$, the symbols ${}^{\perp}\mathcal A$
and $\mathcal A^{\perp}$ mean vanishing of every Hom into, respectively
out of, that class, with the shifts already included in the class.

We next prove reflection of perpendicular conditions for every
$F\in D^b\Coh^\Gamma(Y)$.
A failure of the right perpendicular at index $b$ is witnessed by
\begin{equation}\label{eq:weakboundary}
 \Hom_Y(i_*Q,F[n]\wt k)\ne0,\qquad n+k\ge b.
\end{equation}
If $\mathcal H^q(F)=0$ for $q<m$, then $n\ge m$ in every
nonzero group \eqref{eq:weakboundary}, by ordinary cohomological
orthogonality.  If $j_*F$ lies in the ambient perpendicular, ambient
Hom vanishes, and the same triangle lowers $n$ while preserving
$n+k\ge b$.  This contradicts the lower bound.
Conversely, for $E\in\cD_C(X)_{\ge b}$, derived adjunction gives
\[
 \Hom_X(E,j_*F)=\Hom_Y(Lj^*E,F)=0
 \quad\text{if }F\in\cD_C(Y)_{\ge b}^{\perp}.
\]
This proves the right-perpendicular equivalence.

\subsection{Duality and lifting for arbitrary sources}

Put $n=\dim\Lie(G)$ and $r=\rk G$, and use the dualizing complexes
\[
 \omega_X=\cO_X[r]\wt{-n-r},\qquad
 \omega_Y=j^!\omega_X,\qquad
 \mathbb D_Y=R\mathcal Hom_Y(-,\omega_Y).
\]
These give bounded biduality on the coherent derived categories.
We compute the normalization on $C$.  Put $s=\dim C$, so
$d_C=n-r-s$.  The determinant of the adjoint representation of $G$
is trivial; consequently the Kazhdan torus acts on $\det T_xX$
with weight $-2n$.  Choose a nondegenerate invariant form
$(\, ,\,)$ on $\Lie(G)$, which exists for $p>h$.
The Kirillov symplectic form on $C$ is
\[
 \beta_x([a,x],[b,x])=(x,[a,b]).
\]
For $\sigma_z=(\tau(z),z)$, invariance of the form gives
$\beta_x(\sigma_zv,\sigma_zw)=z^{-2}\beta_x(v,w)$.
Nondegeneracy pairs a torus weight $a$ with weight $-2-a$,
so the weight of $\det T_xC$ is $-s$.
The $G$-stabilizer preserves $\beta_x$, and its determinant on
$T_xC$ is one.  Thus these are equalities of full stabilizer
characters.  For the normal bundle $N_{C/X}=\cW^\vee$ this gives
\[
 \det N_{C/X}=\cO_C\wt{2n-s},\qquad
 u^!\cO_X=\cO_C[-n+s]\wt{2n-s}.
\]
The second formula is the regular-immersion duality formula.
Transitivity now gives
\begin{equation}\label{eq:orbit-duality}
 i^!\omega_Y=u^!\omega_X=\cO_C[-d_C]\wt{d_C}.
\end{equation}
In particular,
$\mathbb D_Y(i_*T[a]\wt{-a})
 =i_*T^*[-d_C-a]\wt{d_C+a}$.
Hence duality preserves the local coheart, exchanges $\ge b$
and $\le-b$, and commutes with closed pushforward.
It gives left-perpendicular reflection.

For $G'\in\cD_C(Y)_{\le a+1}$, put $E=\mathbb D_YG'$.
Then $E\in\cD_C(Y)_{\ge-a-1}$, so its counit cocone lies in
$\cD_C(Y)_{\ge-a}$ by \eqref{eq:strict-functor}.  Dualizing its
triangle gives
\[
 \Cone(G'\to j^!j_*G')\in\cD_C(Y)_{\le a}.
\]
Therefore
\begin{equation}\label{eq:Homlift}
 F\in{}^\perp\cD_C(Y)_{\le a},\quad
 G'\in\cD_C(Y)_{\le a+1}
 \ \Longrightarrow\
 \Hom_Y(F,G')\twoheadrightarrow\Hom_X(j_*F,j_*G').
\end{equation}
The source $F$ is any bounded coherent object: apply
$\Hom(F,-)$ to the right-adjunction triangle, whose third term lies
in $\cD_C(Y)_{\le a}$.
Both $Lj^*$ and $j^!$ are bounded on the ambient bounded coherent
category: locally, every coherent $\cO_X$-module has a finite
locally free resolution because $X$ is regular of finite dimension.

\subsection{A finite correction along one closed orbit}

Let $F\in D^b\Coh^\Gamma(Y)$ be arbitrary.  The objects
$Lu^*j_*F$ and $u^!j_*F$ are bounded, because $X$ is regular.
Boundedness of the orbit co-$t$-structure, adjunction and reflection
give integers $\alpha\le-1$, $\beta\ge1$ such that
\begin{equation}\label{eq:initial-bounds}
 F\in{}^\perp\cD_C(Y)_{\le\alpha}
       \cap\cD_C(Y)_{\ge\beta}^{\perp}.
\end{equation}

Suppose first that $\alpha<-1$.  Put $A_F=Lu^*j_*F$.
The lower bound in \eqref{eq:initial-bounds} says
$A_F\in D^b\Coh^\Gamma(C)_{\ge\alpha+1}$.  Choose a
co-$t$-decomposition
\[
 G_1\longrightarrow A_F\longrightarrow G_2\longrightarrow,
 \qquad G_1\ge\alpha+2,\quad G_2\le\alpha+1.
\]
The rotated triangle and extension closure show that
$G_2\ge\alpha+1$ as well.  Thus $G_2$ is pure of co-$t$-degree
$\alpha+1$.
The morphism
\[
 j_*F\longrightarrow u_*Lu^*j_*F\longrightarrow u_*G_2
\]
lifts, by \eqref{eq:Homlift}, to a morphism $F\to i_*G_2$ on $Y$.
Define $F'$ by the triangle
\begin{equation}\label{eq:correction-triangle}
 F'\longrightarrow F\longrightarrow i_*G_2\longrightarrow.
\end{equation}
It agrees with $F$ on the entire invariant open $Y\setminus C$.
The object $i_*G_2[-1]$ has pure co-$t$-degree $\alpha+2$.
Since $\alpha+2\le\beta-1$, the rotated triangle preserves both
bounds in \eqref{eq:initial-bounds}.

It remains to improve the lower bound at its new boundary.
Let $H_C=\cT[n]\wt k$ have pure degree $\alpha+1$, so
$n+k=-\alpha-1$.  The truncation triangle gives the exact sequence
\[
 \Hom_C(G_2,H_C)\longrightarrow\Hom_C(A_F,H_C)
 \longrightarrow\Hom_C(G_1,H_C)=0.
\]
Every morphism $j_*F\to u_*H_C$ therefore factors through the
chosen map $j_*F\to u_*G_2$.  Indeed, adjunction identifies it
with a map $A_F\to H_C$, which lifts to a map $G_2\to H_C$.
After pushing the latter forward, one obtains the factorization.
Consequently the first arrow in the following exact segment is
surjective:
\begin{align*}
 \Hom_X(u_*G_2,u_*H_C)&\longrightarrow
 \Hom_X(j_*F,u_*H_C)\longrightarrow
 \Hom_X(j_*F',u_*H_C)\\
 &\longrightarrow\Hom_X(u_*G_2[-1],u_*H_C)=0.
\end{align*}
The last vanishing is co-$t$-orthogonality, since its source has
degree $\alpha+2$ and its target degree $\alpha+1$.
Thus $\Hom_X(j_*F',u_*H_C)=0$ for every boundary generator.
Together with the old lower bound, this gives the improved
ambient perpendicular condition; reflection brings it back to $Y$:
\[
 F'\in{}^\perp\cD_C(Y)_{\le\alpha+1}
       \cap\cD_C(Y)_{\ge\beta}^{\perp}.
\]
Repeat until $\alpha=-1$.  Duality changes the remaining bounds
to lower bound $-\beta$ and upper bound $1$.  The same construction
raises the former one step at a time; dualizing back lowers $\beta$
to $1$ while preserving $\alpha=-1$.  Each operation decreases
$(-1-\alpha)+(\beta-1)$, so the process terminates.  We obtain an object, still on $Y$, with
\begin{equation}\label{eq:corrected}
 F^{\mathrm{corr}}\in{}^\perp\cD_C(Y)_{\le-1}
                  \cap\cD_C(Y)_{\ge1}^{\perp},
 \qquad
 F^{\mathrm{corr}}|_{Y\setminus C}\cong F|_{Y\setminus C}.
\end{equation}

\section{Constructing a reduced source for each ambient silting object}
\label{sec:reducedsource}

Let $Z=\overline{C_0}_{\red}$ and let $\cT$ be an indecomposable tilting
bundle on $C_0$.  Start with
$\cT[-d_{C_0}/2]\wt{d_{C_0}/2}$ on the open orbit.  Choose an increasing
chain of invariant opens from $C_0$ to $Z$, adding one orbit at each step
so the new orbit is closed in the new open.

A bounded equivariant coherent complex extends from an invariant
open of a noetherian quasi-affine scheme.  Indeed, let $h:V\hookrightarrow Y$
be that open immersion and let $F^\bullet$ be the complex on $V$.
The terms $h_*F^q$ are quasicoherent.  Quasi-affineness supplies finitely
many global sections whose restrictions generate $F^q$; rationality
of the group action places them in finite-dimensional stable spaces.
Let $A^q\subset h_*F^q$ be the coherent equivariant subobject they
generate.  Define
\[
 E^q=A^q+d(A^{q-1})\subset h_*F^q.
\]
Then $d(E^q)\subset E^{q+1}$ since $d^2=0$.  These terms form a bounded
equivariant coherent complex restricting to $F^\bullet$.
Extend in this way at each step and apply the correction of
Section~\ref{sec:correction} along the new orbit.

The ambient neighborhood can always be chosen smooth.  If the new open is
$U\subset Z$, let $D=Z\setminus U$, closed in $\Lie(G)$, and take
$X=\Lie(G)\setminus D$.  Then $U$ is closed in $X$.  If $C$ is closed
in $U$, its boundary is in $D$, so $C$ is closed in $X$ as required.
Write $j:U\hookrightarrow X$ for this closed immersion.
The normal-cone coefficients are unchanged by this restriction.

Each correction preserves the complex on the entire previous
invariant open, and therefore preserves all derived orbit conditions
already obtained there.  Write $F$ for the corrected complex on $U$.
For the new orbit write $u_C:C\hookrightarrow X$.
Equation \eqref{eq:corrected}, reflection and ambient adjunction give
\[
 Lu_C^*j_*F\in D^b\Coh^\Gamma(C)_{\ge0},\qquad
 u_C^!j_*F\in D^b\Coh^\Gamma(C)_{\le0}.
\]
At the initial open orbit, its pushed balanced tilting bundle is
in the ambient local coheart.  By adjunction, $Lu^*$ sends the
nonnegative supported part to the nonnegative orbit part, while
$u^!$ sends the nonpositive supported part to the nonpositive orbit
part.  These two single-sided consequences of co-$t$-exactness give
the initial inequalities.

After finitely many steps we have $F_Z\in D^b\Coh^\Gamma(Z)$.
For $q:Z\hookrightarrow\cN$, its pushforward satisfies the ambient
orbit inequalities at every orbit of $Z$, and both restrictions vanish
at orbits outside $Z$.  Hence \cite[Lemma~6.10 and Theorem~7.2]{AHsilting}
put $q_*F_Z$ in the established supportive coheart.

Decompose $q_*F_Z$ into indecomposables
$\cS_{\cN}(C,\cT')[a]\wt{-a}$ in the ambient coheart.
Each summand has support contained in $Z$.  On the invariant open
$V=\cN\setminus(Z\setminus C_0)$, every summand labelled by a boundary
orbit vanishes.  A summand with label $C_0$ restricts to
\[
 i_{0*}\cT'[-d_{C_0}/2+a]\wt{d_{C_0}/2-a},
 \qquad i_0:C_0\hookrightarrow V.
\]
This object is nonzero and indecomposable: its degree-zero
endomorphism ring is that of the indecomposable orbit bundle $\cT'$.
The total restriction is the single indecomposable
$i_{0*}\cT[-d_{C_0}/2]\wt{d_{C_0}/2}$.
Hence exactly one summand survives, with multiplicity one.
Equality of its unique nonzero ordinary cohomology degree gives
$a=0$, and equality of the remaining sheaves gives $\cT'=\cT$.
The surviving summand is therefore $\cS_{\cN}(C_0,\cT)$.

Every ordinary cohomology sheaf of $q_*F_Z$ is annihilated by $I_Z$, since
$q_*$ is exact and $F_Z$ is defined on the reduced scheme $Z$.
Its direct summands inherit annihilation.  This proves
\eqref{eq:geometric-goal}.

Apply this construction to the silting complex corresponding to
$T_\lambda$, whose reduced support is $Z_\lambda$.
Since $\cN$ is affine, the cohomology of its global sections is the
global sections of its ordinary cohomology sheaves.  The comparison
\cite[Theorem~8.1]{AHsilting} is compatible with the $R$-module action,
so $H^\bullet(\bG_1,T_\lambda)$ is annihilated by $I_{Z_\lambda}$.
Its known ordinary support is $Z_\lambda$.  Therefore
\[
 I_{Z_\lambda}\subset\Ann_R H^\bullet(\bG_1,T_\lambda)
 \subset\sqrt{\Ann_R H^\bullet(\bG_1,T_\lambda)}=I_{Z_\lambda},
\]
proving Theorem~\ref{thm:relative} for the simple types treated above.

\section{Type A, reductive groups, and the traditional conclusion}
\label{sec:reductions}

For $\mathrm{GL}_N$ and $p>N=h_{A_{N-1}}$, the relative reduced-support
statement is \cite[Theorem~7.6]{AHcot}.  To pass to $\mathrm{SL}_N$,
use $\mathrm{SL}_N\times\Gm\to\mathrm{GL}_N$ with kernel $\mu_N$.
An $\mathrm{SL}_N$ tilting can be tensored with a torus character chosen
to have trivial kernel action.  When considering nonzero first-kernel
cohomology, choose this character also divisible by $p$; the two congruence
conditions are compatible because $p\nmid N$.  Torus first kernels are
diagonalizable and have exact invariants.  This identifies the relevant
cohomology with the $\mathrm{GL}_N$ case and preserves the nilpotent cone
and its reduced orbit ideals.

For a general connected reductive group, take the central isogeny from
a torus times the simply connected simple factors.  Its finite kernel can
be chosen of order prime to $p$ under $p>h$.  The induced map on first
Frobenius kernels is an isomorphism.  Pullback of an indecomposable tilting is a torus
character times an external tensor product of indecomposable tiltings.
K\"unneth gives the tensor product of their cohomology modules (or zero
if the torus character has no first-kernel invariants).  The tensor product
is annihilated by the ideal of the product of the reduced factor orbit
closures.  That product is reduced over the algebraically closed field.
Ordinary relative support identifies this closed set with the orbit label
for the original root datum, and hence identifies its unique reduced ideal.
This proves Theorem~\ref{thm:relative} in the full stated scope.

To prove Corollary~\ref{cor:radical}, let $T$ be any finite-dimensional
tilting module and decompose
\[
 T^*\otimes T\cong\bigoplus_i D_i
\]
into indecomposable tiltings.  Tensor--Hom adjunction gives a natural
$R$-module isomorphism
\[
 \Ext^\bullet_{\bG_1}(T,T)
       \cong\bigoplus_i H^\bullet(\bG_1,D_i).
\]
The $R$-action on the left is given by tensoring a unit extension
with $T$; tensor--Hom adjunction carries it to cup product on the
right, proving the asserted $R$-linearity.
Write $D_i=T(\mu_i)$.  The vanishing statement preceding
\cite[Theorem~8.1]{AHsilting} gives
$H^\bullet(\bG_1,D_i)=0$ unless $\mu_i=w_\lambda\bullet0$ for a
dominant $\lambda$.  Thus Theorem~\ref{thm:relative} covers every
nonzero summand, and its annihilator is radical.
The annihilator of a finite direct sum is the intersection of the
annihilators.  If a power of $f$ lies in every one of these radical
ideals, then $f$ lies in every one of them.  Their intersection is
therefore radical, so
\[
 \Ann_R\Ext^\bullet_{\bG_1}(T,T)
 =\sqrt{\Ann_R\Ext^\bullet_{\bG_1}(T,T)}.
\]
This proves Corollary~\ref{cor:radical}.  By the ordinary support
theorem \cite[Theorem~1.1]{UserHumphreys}, namely
\eqref{eq:ordinary-input}, the radical is
$I_{\overline{C(w)}_{\red}}$, proving
Corollary~\ref{cor:traditional}.  The orbit in
\eqref{eq:ordinary-input} is expressed on $\cN$ using the root-datum
identification of reduced nilpotent orbit closures for $G$ and $\bG$.
Thus both annihilator ideals are taken in the ring \eqref{eq:ring}.
The finite-sum reduction above is the argument of
\cite[Corollary~7.7]{AHcot}.

\appendix
\section{Exact finite verification}\label{app:verification}

The calculations in Section~\ref{sec:faces} involve finitely many
root systems and rational vertices.  They establish bounds for every
highest weight and every larger characteristic because of
\eqref{eq:vertices}--\eqref{eq:allheight}.  This appendix specifies the
finite verification.  The complete program
\texttt{verify\_scheme\_bounds.py} and all $37$ rational certificates in
\texttt{e8\_dual\_certificates.json} are embedded in the two
\texttt{filecontents*} blocks at the beginning of this article's
\LaTeX\ source.  Compiling that source extracts both files into the
working directory, replacing any existing copies with the embedded
versions.  No separate data download is needed.

These files form part of the finite proof.  The program regenerates all
other finite inputs from the root data below and uses only the standard
library of Python~3.10 or later.  All inputs are supplied; the program
requires no interactive input.  In a directory containing the source, run
\begin{Verbatim}[fontsize=\small]
pdflatex Humphreys_scheme_theoretic.tex
python3 verify_scheme_bounds.py > finite_verification.json
\end{Verbatim}
The first command extracts the files; the second verifies every finite
inequality and records the results.  A successful run reports
\texttt{"status": "PASS"}.  Run Python without \texttt{-O}, since the
exact checks use assertions.  The \LaTeX\ compilation does not execute
Python and requires no shell escape.  The preceding sections prove the
representation-theoretic and geometric consequences of these finite checks.

\subsection{Root data and affine faces}

Use a Cartan matrix $A=(\ip{\alpha_j}{\alpha_i^\vee})$ with diagonal
entries $2$.  Unlisted off-diagonal entries are zero.
For $A_n$, consecutive vertices have entries $(-1,-1)$.
For $B_n$ and $C_n$, use the same chain, with final ordered pair
respectively $(-1,-2)$ and $(-2,-1)$.
For $D_n$, the chain $1,\ldots,n-2$ has two final neighbors
$n-1,n$ at $n-2$.
For $E_n$, the central node $1$ has arms
\[
 (1,2),\qquad(1,3,4),\qquad(1,5,6,\ldots,n).
\]
For $F_4$, the chain has ordered pairs
$(-1,-1),(-1,-2),(-1,-1)$; for $G_2$ use $(-1,-3)$.
All simple edges not specified otherwise are symmetric.
Finite nodes are numbered $1,\ldots,n$, and the affine node is $0$.
The face mask uses bit $i$ for node $i$; the record's vertex-node field
uses the same numbering.  Cartan-matrix and numerator-vector arrays
store finite node $i$ at index $i-1$.

Generate the roots by closing the simple roots under all simple
reflections; generate the coroots by using $A^{\mathsf T}$.
Keep the vectors with nonnegative simple-root coordinates.
This produces the entire positive system, since every positive
nonsimple root is lowered by a simple reflection.
In particular the positive-coroot counts for
$E_6,E_7,E_8,F_4,G_2$ are $36,63,120,24,6$.
The highest coroot gives the marks $m_i$ and $h=1+\sum_i m_i$.

For each nonempty proper face $J$, calculate the truncated $\ell_0(J)$
by the dominant-alcove enumeration in Section~\ref{sec:faces}.
The cutoff is $\lceil S_\rho/p_0\rceil$; a larger cutoff may be
used without changing the result.  Every enumerated alcove is checked
both by its wall-support coefficients and by its hyperplane length.
For every nonautomatic face and every $k\notin J$, construct
$y_{J,k}(p_0)$ exactly.  A common denominator is $m_k$.
All subsequent residue operations are performed on integer numerators.

\subsection{Certificates for \texorpdfstring{$E_8$}{E8}}

For each vertex let $q_\gamma=\ip{y}{\gamma}$ for a positive coroot
$\gamma$.  If $0<q_\gamma<p_0$, its contribution after a finite
Weyl action is either $q_\gamma$ or $p_0-q_\gamma$.
If $q_\gamma$ is $0$ or $p_0$, the contribution is $p_0$ in both
cases.  Thus the corrected residue sum is a constant plus a linear
function of inversion indicators.

Order the positive coroots lexicographically.  List all triples
$(i,j,k)$ with $i<j$ and $\gamma_i+\gamma_j=\gamma_k$ in lexicographic
order of $(i,j)$, using zero-based array indices.  There are $1120$
such triples for $E_8$.  A certificate entry $[t,a,b]$ assigns the
positive multiplier $a/b$ to $z_i+z_j-z_k\ge0$ for triple $t$.
The verifier checks the root addition, reconstructs the objective
from the vertex, and applies \eqref{eq:dualcert}.  All supplied
multipliers use these one-sided inequalities.

At $p_0=31$, exactly $37$ of the $1034$ required $E_8$ vertices
have rootwise corrected margin less than $-128$.  The rational file
contains exactly those vertices.  Each record includes the affine
face, its vertex index, the common denominator, the numerator vector,
the face correction, and the nonzero rational multipliers.  The
verifier checks equality of this record set with the independently
generated exceptional set, proving completeness of the certificate
list.
The $37$ records contain $3281$ nonzero rational multipliers.
Every certified margin is at least $-128$; every other vertex
already satisfies this bound rootwise.  This supplies $D=128$ in
Section~\ref{subsec:origin}: at $p=31$ the height estimate covers
$d\ge33$ and the norm estimate covers $d\le32$.
The embedded certificate data, extracted as
\texttt{e8\_dual\_certificates.json}, have SHA-256 digest
\begin{Verbatim}[fontsize=\footnotesize]
3f8f41f5522385b769a7fa300d8d9751b5dd70c2c483bb73d9f48ace7bbacdc1
\end{Verbatim}

\subsection{The remaining checks}

For $E_6$ at $13$ and $E_7$ at $19$, the minimum rootwise corrected
margins are $-14$ and $-58$.  At $17$ and $29$ the respective margins
are nonnegative.  The $24$ proper-centralizer classical inputs are:
$A_1$ at $7$; $A_n$ for $1\le n\le7$;
$B_n,C_n$ for $2\le n\le7$; and $D_n$ for $4\le n\le7$,
where the threshold is $13$ for ranks at most five, $19$ for rank
six, and $31$ for rank seven.  All $1264$ required vertices are
checked rootwise.  The only negative minima are the three specified
in Section~\ref{sec:proper-centralizers}.

The $F_4$ and $G_2$ Weyl groups are generated by exact reflection
matrices.  Their orders are checked to be $1152$ and $12$.
For $F_4$, the atomic-height inequality is checked on every element.
For $G_2$, the regular residue inequality is checked at $p=7$ and
at the vertices of the $p=8$ relaxation, as described in the proof.
The singular check evaluates all Weyl images of every one of the
$41$ and $6$ required vertices.  These are exhaustive finite checks,
and the monotonicity proved above extends their conclusions to all
larger values of $p$.


\begin{thebibliography}{99}
\bibitem{AJ}
H.~H.~Andersen and J.~C.~Jantzen,
\emph{Cohomology of induced representations for algebraic groups},
Math. Ann. \textbf{269} (1984), 487--525.

\bibitem{AHR}
P.~N.~Achar, W.~Hardesty and S.~Riche,
\emph{On the Humphreys conjecture on support varieties of tilting modules},
Transform. Groups \textbf{24} (2019), 597--657;
\href{https://arxiv.org/abs/1707.07740}{arXiv:1707.07740}.

\bibitem{AHcot}
P.~N.~Achar and W.~Hardesty,
\emph{Co-t-structures on derived categories of coherent sheaves and the
cohomology of tilting modules},
Represent. Theory \textbf{28} (2024), 49--89;
\href{https://doi.org/10.1090/ert/655}{doi:10.1090/ert/655};
\href{https://arxiv.org/abs/2012.06098}{arXiv:2012.06098}.

\bibitem{AHsilting}
P.~N.~Achar and W.~Hardesty,
\emph{Silting complexes of coherent sheaves and the Humphreys conjecture},
Duke Math. J. \textbf{173} (2024), no.~12, 2397--2445;
\href{https://doi.org/10.1215/00127094-2023-0060}{doi:10.1215/00127094-2023-0060};
\href{https://arxiv.org/abs/2106.04268v2}{arXiv:2106.04268v2}.

\bibitem{ARsurvey}
P.~N.~Achar and S.~Riche,
\emph{Tilting modules for reductive algebraic groups: characters and
support varieties}, in Proceedings of the International Congress of
Mathematicians 2026, Vol.~3, SIAM, 2026, 133--152;
\href{https://doi.org/10.1137/25M1805242}{doi:10.1137/25M1805242};
\href{https://arxiv.org/abs/2511.05063}{arXiv:2511.05063}.

\bibitem{Bezrukavnikov}
R.~Bezrukavnikov,
\emph{Cohomology of tilting modules over quantum groups and
t-structures on derived categories of coherent sheaves},
Invent. Math. \textbf{166} (2006), 327--357;
\href{https://arxiv.org/abs/math/0403003}{arXiv:math/0403003}.

\bibitem{Cooper}
B.~J.~Cooper,
\emph{On the support varieties of tilting modules},
J. Pure Appl. Algebra \textbf{214} (2010), no.~11, 1907--1921;
\href{https://doi.org/10.1016/j.jpaa.2009.12.003}{doi:10.1016/j.jpaa.2009.12.003}.

\bibitem{Cotner}
S.~Cotner,
\emph{Centralizers of sections of a reductive group scheme},
\href{https://arxiv.org/abs/2203.15133v3}{arXiv:2203.15133v3},
2 July 2026.

\bibitem{FP}
E.~M.~Friedlander and B.~J.~Parshall,
\emph{Cohomology of Lie algebras and algebraic groups},
Amer. J. Math. \textbf{108} (1986), 235--253.

\bibitem{FPSupport}
E.~M.~Friedlander and B.~J.~Parshall,
\emph{Support varieties for restricted Lie algebras},
Invent. Math. \textbf{86} (1986), 553--562;
\href{https://doi.org/10.1007/BF01389268}{doi:10.1007/BF01389268}.

\bibitem{FS}
E.~M.~Friedlander and A.~Suslin,
\emph{Cohomology of finite group schemes over a field},
Invent. Math. \textbf{127} (1997), 209--270.

\bibitem{GK}
V.~Ginzburg and S.~Kumar,
\emph{Cohomology of quantum groups at roots of unity},
Duke Math. J. \textbf{69} (1993), no.~1, 179--198;
\href{https://doi.org/10.1215/S0012-7094-93-06909-8}{doi:10.1215/S0012-7094-93-06909-8}.

\bibitem{HM}
C.~Hague and G.~McNinch,
\emph{Some good-filtration subgroups of simple algebraic groups},
J. Pure Appl. Algebra \textbf{217} (2013), 2400--2413;
\href{https://arxiv.org/abs/1205.1719}{arXiv:1205.1719}.

\bibitem{Hardesty}
W.~Hardesty,
\emph{On support varieties and the Humphreys conjecture in type A},
Adv. Math. \textbf{329} (2018), 392--421;
\href{https://arxiv.org/abs/1507.00970}{arXiv:1507.00970}.

\bibitem{Humphreys}
J.~E.~Humphreys,
\emph{Comparing modular representations of semisimple groups and their
Lie algebras}, in Modular Interfaces (Riverside, CA, 1995),
AMS/IP Stud. Adv. Math.~4, Amer. Math. Soc., 1997, 69--80;
\href{https://doi.org/10.1090/amsip/004/05}{doi:10.1090/amsip/004/05}.

\bibitem{LusztigCells}
G.~Lusztig,
\emph{Cells in affine Weyl groups. IV},
J. Fac. Sci. Univ. Tokyo Sect. IA Math. \textbf{36} (1989), 297--328.

\bibitem{Ostrik}
V.~Ostrik,
\emph{Support varieties for quantum groups},
Funct. Anal. Appl. \textbf{32} (1998), 237--246.

\bibitem{Parker}
A.~E.~Parker,
\emph{On the good filtration dimension of Weyl modules for a linear
algebraic group}, J. Reine Angew. Math. \textbf{562} (2003), 5--21;
\href{https://arxiv.org/abs/math/0507552}{arXiv:math/0507552}.

\bibitem{PS}
B.~Parshall and L.~Scott,
\emph{A semisimple series for $q$-Weyl and $q$-Specht modules},
in Recent Developments in Lie Algebras, Groups and Representation Theory,
Proc. Sympos. Pure Math.~86, Amer. Math. Soc., 2012, 277--310;
Appendix~I of
\href{https://arxiv.org/abs/1109.1489}{arXiv:1109.1489}.

\bibitem{StacksCompletion}
The Stacks Project Authors, \emph{The Stacks Project},
Tags \href{https://stacks.math.columbia.edu/tag/0BNH}{0BNH} and
\href{https://stacks.math.columbia.edu/tag/0919}{0919}.

\bibitem{UserHumphreys}
Q.~Tang, \emph{The Humphreys support conjecture}, preprint, 2026;
\url{https://hexagonmath.org/2611.00364v1}.

\bibitem{TotaroGL}
B.~Totaro, \emph{Projective resolutions of representations of $\mathrm{GL}(n)$},
J. Reine Angew. Math. \textbf{482} (1997), 1--13;
\url{https://www.math.ucla.edu/~totaro/papers/public_html/gl.pdf}.

\bibitem{TotaroRes}
B.~Totaro, \emph{The resolution property for schemes and stacks},
J. Reine Angew. Math. \textbf{577} (2004), 1--22;
\url{https://www.math.ucla.edu/~totaro/papers/public_html/res.pdf}.
\end{thebibliography}
\end{document}